\pdfoutput=1
\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,mathtools,needspace}
\newcommand{\trp}{\mathsf T}
\usepackage[textwidth=6.5in,vmargin=1in,headheight=15pt,headsep=17pt,footskip=28pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,array,booktabs,enumitem,fancyhdr,xcolor}
\usepackage[font=small,labelfont=bf,labelsep=period]{caption}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\definecolor{ink}{RGB}{25,61,79}
\definecolor{sea}{RGB}{0,118,110}
\definecolor{pale}{RGB}{222,236,238}
\hypersetup{pdfsubject={Terminal cuts, modular orientations and signed flows},
 pdfkeywords={circular flows, terminal cuts, signed graphs, frame bases},
 pdftitle={Terminal cuts and flows in ordinary and signed graphs},
 pdfauthor={Amir Jafari}}

\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{remark}
\newtheorem{ex}[thm]{Example}
\newtheorem{rem}[thm]{Remark}
\numberwithin{equation}{section}

\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\RZ}{\R/\Z}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\bd}{\partial}
\newcommand{\one}{\mathbf 1}
\newcommand{\sm}{\setminus}
\newcommand{\D}{\mathcal D}
\newcommand{\fr}{\operatorname{fr}}
\newcommand{\supp}{\operatorname{supp}}

\newcommand{\topic}[1]{\par\Needspace{3\baselineskip}\medskip\noindent{\bfseries\color{ink}#1.}\enspace}
\newcommand{\step}[1]{\par\smallskip\noindent\textit{#1.}\enspace}
\newcommand{\room}[1]{\par\begingroup\dimen0=\pagetotal\advance\dimen0 by #1\relax
 \ifdim\dimen0>\pagegoal\vfil\penalty-10000 \fi\endgroup}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{\texttt{arXiv:#1}}}
\newcommand{\hexref}[1]{\href{https://hexagonmath.org/#1}{\texttt{Hexagon:#1}}}

\setlist{itemsep=2pt,topsep=4pt,leftmargin=2.2em}
\setlist[enumerate,1]{label=\textup{(\alph*)}}

\tikzset{
 vx/.style={circle,inner sep=1.5pt,fill=ink},
 sv/.style={circle,inner sep=1.15pt,fill=ink},
 lab/.style={font=\small},
 slab/.style={font=\footnotesize},
 neg/.style={ink,line width=.65pt},
 plus/.style={sea,line width=2.1pt},
 >={Stealth[length=5pt,width=4pt]}}

\title{\vspace*{-.6in}\color{ink}\bfseries Terminal cuts and flows in\\[2pt]ordinary and signed graphs}
\author{Amir Jafari\\[2pt]\small New Uzbekistan University, Tashkent, Uzbekistan\\[-1pt]
\small\texttt{a.jafari@newuu.uz}}
\date{\small December 2026}
\begin{document}
\maketitle
\vspace{-1.4em}

\begin{abstract}
Every graph with $t>0$ odd-degree vertices and all odd cuts of size at
least $\ell\ge3$ has a circular $2\ell/(\ell-2+2/t)$-flow in an
orientation whose indegree and outdegree differ by at most one at each
vertex. For the set $T$ of odd-degree vertices we also obtain
$\lfloor t\ell/(2t-2)\rfloor$ edge-disjoint $T$-joins admitting
orientations with a common boundary. Both results follow from a sharp
partition theorem for arbitrary even sets of terminals.

For odd $p\ge3$, a $2p$-edge-connected signed graph has an integer
flow with magnitudes in $\{p-1,p,p+1\}$ exactly when its frustration
index is even or at least $p$. At edge-connectivity $2p+1$, values
$0,\pm1$ realize every compatible boundary modulo $p$ with any
prescribed even set of odd-degree vertices in the support if and
only if the frustration index is zero or at least $(p-1)/2$.
Under the hypothesis of $p$ disjoint frame bases alone, every
compatible boundary has a realization in which the zero edges form
an even number of pairwise anticomplete negative cycles.

Cut parity improves the circular bound for small $t$. We obtain a
nowhere-zero integer $3$-flow for $\ell\ge5$ and $t\le14$, and a
circular $5/2$-flow for $\ell\ge9$ and $t\le16$.
\end{abstract}

\noindent{\small\textbf{2020 Mathematics Subject Classification.}
Primary 05C21. Secondary 05C22, 05C40, 05C05.}

\section{Introduction}\label{sec:intro}

An Eulerian orientation supports a flow of constant value one.
How far must the values deviate from one when some degrees are odd?
We give a bound in terms of the smallest odd cut, valid for any
number of odd-degree vertices.

\begin{thm}[Nearly balanced flows]\label{intro:general}
Let $H$ have $t>0$ odd-degree vertices and suppose that every odd cut
has size at least $\ell\ge3$. Then
\[
             \phi_c(H)\le \frac{2\ell}{\ell-2+2/t}.
\]
A flow of this parameter exists in an orientation with indegree and
outdegree differing by at most one at every vertex.
\end{thm}

Here a circular $r$-flow assigns values in $[1,r-1]$ to oriented edges
with equal inflow and outflow at each vertex. The least such $r$ is
$\phi_c(H)$. We call the orientation in Theorem~\ref{intro:general}
\emph{nearly balanced}. The key choice is which odd vertices have one more outgoing edge
and which have one more incoming edge. The same choice controls a
packing problem.

A $T$-join is an edge set whose odd-degree vertices are exactly $T$.
A $T$-cut separates $T$ into two odd parts. We write $\bd x$ for
net outflow, with respect to fixed reference directions.

\begin{thm}[A common boundary]\label{intro:pack}
Let $T$ consist of $t>0$ terminals, with $t$ even. If every $T$-cut has
at least $k\ge1$ edges, then there are
$\lfloor tk/(2t-2)\rfloor$ edge-disjoint $T$-joins that can be
oriented with the same boundary, equal to $\pm1$ on $T$ and zero elsewhere.
\end{thm}

We give the terminals signs of total zero, taking the odd-degree
vertices as terminals in Theorem~\ref{intro:general}. If the smallest
$T$-cut has size $k$, we can ensure that on either side of every cut of
size $d$ the numbers of positive and negative terminals differ by at
most $(2-2/t)d/k$. The factor $2-2/t$ is sharp even in the plane. The proof keeps track
of the number of terminals in Naserasr's splitting and contraction
argument \cite[Theorems~2 and~16]{N}. Contraction leads to a more
general problem of routing residues modulo one. Theorems~\ref{disc}
and~\ref{routing} solve the two problems with capacities.
Corollaries~\ref{oddcuts} and~\ref{pack} give the statements above.
The companion paper \cite{Color} develops the plane coloring applications.

\topic{Prescribing a boundary}
There is a second way to specify the odd vertices. Assign each edge
a value in $\{0,\pm1\}$ and ask that the nonzero edges have odd-degree
set $T$. For odd $p$, this condition and a boundary
modulo $p$ together specify the boundary modulo $2p$. A spanning-tree
packing gives a useful sufficient condition.

\begin{cor}[One extra edge]\label{intro:tree}
Let $p\ge3$ be odd and $H$ be $p$-edge-connected. Suppose that
adding one edge gives $p$ edge-disjoint spanning trees. For every
zero-sum boundary $\beta$ modulo $p$ and every even vertex set $T$,
some $x\in\{0,\pm1\}^{E(H)}$ satisfies
\[
          \bd x\equiv\beta\pmod p,\qquad O(\supp x)=T,
\]
where $O(F)$ denotes the odd-degree vertices of $F$.
\end{cor}

Indeed, the original graph has at least $p(j-1)-1$ crossing edges
in each partition into $j\ge3$ parts. Apply Theorem~\ref{trees}(a)
to the combined boundary. Example~\ref{sharp} shows why two extra
edges need not suffice.

\topic{Signed graphs}
In a signed graph an edge may have the same incidence sign at both
ends. Let $A$ denote its bidirected incidence matrix. A boundary
$\beta$ is \emph{compatible} if it lies in the image of $A$ modulo
$p$. A flow satisfies $Af=0$. The frustration index $\varphi$ is
the minimum number of edges whose deletion leaves no cycle with an
odd number of negative edges.

\begin{thm}[Signed boundaries and flows]\label{intro:signed}
Let $p\ge3$ be odd and $(G,\sigma)$ a signed graph.
\begin{enumerate}
\item If $G$ is $(2p+1)$-edge-connected, the equations
$Ax\equiv\beta\pmod p$ and $O(\supp x)=T$ admit a solution
$x\in\{0,\pm1\}^{E(G)}$ for every compatible $\beta$ and every even
vertex set $T$ if and only if $\varphi=0$ or $\varphi\ge(p-1)/2$.
\item If $G$ is $2p$-edge-connected, there is an integer flow with
magnitudes in $\{p-1,p,p+1\}$ if and only if $\varphi$ is even or
$\varphi\ge p$.
\end{enumerate}
\end{thm}

In a connected signed graph containing a negative cycle,
fixing a compatible boundary modulo $2p$ leaves two possible classes modulo $2pA\Z^E$. We solve the problem
for a fixed class in Theorem~\ref{class}. The proof combines lattice
approximation with a rounding argument based on the factor construction
of Han, Li, Lu and Luo \cite{HLLL}. Theorem~\ref{presc} and
Corollary~\ref{magnitudes} then give Theorem~\ref{intro:signed}.
Dividing the flow in (b) by $p-1$ recovers a circular
$2p/(p-1)$-flow \cite{CF}.

A frame basis is a maximal independent set of columns of $A$.
The signed modular Nash--Williams conjecture \cite{SM} asks whether
$p$ disjoint frame bases suffice to realize every compatible boundary
by signs. The next theorem describes where a partial realization can
leave zeros.

\begin{thm}[The zero edges]\label{intro:zeros}
Let $p\ge3$ be odd. If a connected signed graph has $p$ edge-disjoint
frame bases, then for every compatible $\beta$ there is a vector
$x\in\{0,\pm1\}^E$ with $Ax\equiv\beta\pmod p$ whose zero edges form
an even number of vertex-disjoint negative cycles. No edge joins
distinct cycles in this family.
\end{thm}

Theorem~\ref{residual} also controls paths between these cycles.
For zero boundary, the lift in Section~\ref{sec:residual} assigns
magnitude $p$ exactly to the edges of these cycles.
Theorem~\ref{local} localizes failure at two-edge cuts when every
cut separating two unbalanced shores has size at least two.

\topic{Small numbers of odd vertices}
For ordinary graphs with odd cuts of size at least $2p-1$,
Theorem~\ref{intro:general} gives a circular $2p/(p-1)$-flow for
$t\le2p$. Here a signing of the odd vertices has discrepancy of the same
parity as the cut size. This extends the range, and a single exchange of two
signs gives a further improvement for $p=3$.

\begin{thm}[Few odd vertices]\label{intro:few}
Let $p\ge2$ be an integer. If every odd cut of $H$ has at least
$2p-1$ edges, then $H$ admits a nearly balanced circular
$2p/(p-1)$-flow provided that the number of odd-degree vertices is
at most $2p+6$ for odd $p$ or $2p+4$ for even $p$.
For $p=3$ we may allow fourteen odd-degree vertices and take the flow
integral.
\end{thm}

Theorem~\ref{ordinary} gives the general bounds. Theorem~\ref{fourteenflow}
and Appendix~\ref{app} treat the extra case. Under the same odd-cut
hypothesis for $p=3$, Li, Luo and Wang \cite[Lemma~2.14]{LLW} assumed
at most thirteen vertices in total. For $t\ge2$ odd-degree vertices,
Lai and Zhang \cite{LZ} obtained a $3$-flow at edge-connectivity
$4\lceil\log_2 t\rceil$. With odd cuts of size at least seven,
Han et al.\ \cite[Theorem~4.6]{HLLW20} obtained a parameter below
three for $t\le12$.

\section{Preliminaries}\label{sec:prelim}

\subsection{Cuts, joins and boundaries}\label{sec:cuts}\label{sec:boundary}

Graphs are finite and may have loops and parallel edges unless called
simple. A link has distinct ends. A loop contributes two to the degree
$d(v)$. A cycle is a connected $2$-regular subgraph, possibly a loop
or a digon.

For $H=(V,E)$ and $S\subseteq V$, let $\delta(S)$ be the cut of links
with exactly one end in the shore $S$ and write $d(S)=|\delta(S)|$.
For functions on vertices or edges write $b(S)=\sum_{v\in S}b(v)$
and $c(F)=\sum_{e\in F}c_e$. Denote the indicator of a set $X$
by $\one_X$ and the all-ones vector by $\one$.
Let $O(F)$ be the odd-degree set of $(V,F)$ and $O(H)=O(E)$. Counting
ends gives
\begin{equation}\label{handshake}
 |\delta(S)\cap F|\equiv |S\cap O(F)|\pmod 2 .
\end{equation}
For $T\subseteq V$ of even cardinality a \emph{$T$-cut} has $|S\cap T|$
odd and a \emph{$T$-join} is a set $J$ with $O(J)=T$. Every $T$-join
meets every $T$-cut oddly. In a connected graph a join exists by pairing
the terminals and taking the symmetric difference of paths joining the
pairs. The $O(H)$-cuts are precisely the odd cuts.

Fix reference directions. The boundary $\bd h(v)$ of an edge vector
is the sum of its values leaving $v$ minus the sum entering $v$.
A reversal negates the corresponding value. Loops contribute zero.
For a real vector, cancellation within $S$ gives
\begin{equation}\label{cutbound}
 |\bd h(S)|\le\sum_{e\in\delta(S)}|h_e| .
\end{equation}

\begin{lem}[Cut criterion]\label{feasible}
Given $b\in\R^V$ and $c\in\R_{\ge0}^E$, there is a vector $h$ with
$\bd h=b$ and $|h_e|\le c_e$ exactly when
$|b(S)|\le c(\delta(S))$ for all $S\subseteq V$. Integral data admit
an integral solution.
\end{lem}
\begin{proof}
Necessity follows from \eqref{cutbound}. Conversely $b(V)=0$.
Replace each link by opposite arcs of capacity $c_e$, supply the
positive entries from a source and drain the negative ones to a sink.
The cut with $S$ on the source side has capacity
$\sum_{b(v)>0} b(v)+c(\delta(S))-b(S)$. Max-flow min-cut gives
saturation, integrally for integral data. Subtract opposite arc flows.
\end{proof}

\begin{lem}\label{round}
If all values of $\bd u$ are integers, there is an integral vector $x$ with
$\bd x=\bd u$ and $\lfloor u_e\rfloor\le x_e\le\lceil u_e\rceil$ for every $e$.
\end{lem}

\begin{proof}
The edges with nonintegral entries have no vertex of degree one,
since the boundary is integral. If any remain, they contain a cycle.
Send flow around it until one entry reaches an integer, staying within
the given bounds. This preserves the boundary and reduces the number
of nonintegral entries.
\end{proof}

\subsection{Approximating a boundary modulo a lattice}

We give the matrix form because both ordinary and bidirected incidence
will occur. The argument uses the lattice method of Alon, Buci\'c
and Davies \cite{ABD}, as adapted to flows in \cite{M,N}. See also
\cite[Lemma~2.4]{CF} for the shifted formulation.

Let $A$ be an integral matrix with columns $a_e$, $e\in E$. Put
$m=|E|$, write $r(F)$ for the column rank on $F$, and set $r=r(E)$
and $\Lambda=A\Z^E$. A basis is a set of $r$ independent columns.
For the terminal theorem we need only
Corollary~\ref{dense}. Sections~\ref{sec:presc} and~\ref{sec:bidirected} use both the
individual coordinate bounds and the signs at equality.

\begin{lem}[Basis weights]\label{cost}
Suppose $\tau>0$ and
\begin{equation}\label{rankcond}
 |E\sm F|\ge \tau(r-r(F))\qquad(F\subseteq E).
\end{equation}
For $0\le v_e\le 1/\tau$ there is a convex combination $t$ of basis
indicators with $t_e\le1/\tau$ and
\[
 \sum_e(t_e-v_e)_+\le\Delta(v):=
 \max_{F\subseteq E}\bigl(r-r(F)-v(E\sm F)\bigr).
\]
Here $a_+=\max\{a,0\}$.
\end{lem}
\begin{proof}
Starting at zero, increase each coordinate as far as possible subject
to $t(F)\le r(F)$ for all $F$ and $t\le v$. A coordinate below its cap
lies in a tight rank set, which stays tight. Tight sets are closed
under union by submodularity. Their union $F$ gives
$t(E)=r(F)+v(E\sm F)\ge r-\Delta(v)$. Raise the caps to $1/\tau$
and continue. The same argument and \eqref{rankcond} give total $r$.
Only the second round can contribute to the sum of excesses.

To see that $t$ is a convex combination of basis indicators, order the
columns by decreasing coefficients of any linear objective. A greedy
basis attains the rank bound on every prefix and has the same total as
$t$. Summation by parts shows that its objective is at least that of
$t$. Separation proves the claim.
\end{proof}

\begin{lem}[Nearest representative]\label{nearestL}
Let $b$ lie in the real column span of $A$, let $q$ be a positive
integer, and fix $c\in\R^E$. For any convex combination $t$ of basis
indicators there is $X$ with
\[
 AX\in b+q\Lambda,\qquad |X_e-c_e|\le qt_e/2 .
\]
If $r>0$ and $r(F)>r|F|/m$ for every nonempty proper $F$, we can take
$t_e=r/m$ and prescribe the signs at equality as follows. Fix $w$ with
$w^\trp a_e\ne0$ for every $e$. Whenever equality holds,
$X_e-c_e$ has the sign of $w^\trp a_e$.
\end{lem}
\begin{proof}
The zero-rank case is immediate. Keep independent rows, which determine
all other rows on the column span. For $C=\operatorname{diag}(\exp u_e)$
set $M=ACA^\trp$ and $p_e=C_{ee}a_e^\trp M^{-1}a_e$. First suppose
the weights are fixed. Minimize
\[
 (h-Ac)^\trp M^{-1}(h-Ac)\qquad(h\in b+q\Lambda)
\]
and, when $w$ is given, maximize $w^\trp h$ in the original rows among
the minimizers. The translate is discrete. Put
$X=c+CA^\trp M^{-1}(h-Ac)$. Then $AX=h$, and comparison with
$h\pm qa_e$ gives $|X_e-c_e|\le qp_e/2$. At the upper endpoint
$h-qa_e$ ties, so $w^\trp a_e>0$. The lower endpoint is symmetric.

It remains to choose the weights. The function
$\Phi(u)=\log\det M-t^\trp u$ has gradient $(p_e-t_e)_e$.
By Cauchy--Binet, $\log\det M$ dominates the weight of a maximum-weight
basis, since each nonzero maximal minor has absolute value at least one.
Hence $\Phi\ge0$. At a minimum of $\Phi(u)+\eta\|u\|^2/2$ for $\eta>0$,
comparison with zero gives $\eta\|u\|\le\sqrt{2\eta\Phi(0)}$.
Thus $p_e\to t_e$ as $\eta\downarrow0$. Take a convergent subsequence
of the bounded vectors $X$ and use closedness of the translate.

In the strict case take $t_e=r/m$. Order $u_1\ge\cdots\ge u_m$.
By the greedy basis bound,
\[
 \Phi(u)\ge\sum_{i<m}(u_i-u_{i+1})\bigl(r(\{1,\ldots,i\})-ir/m\bigr).
\]
The right side grows without bound with the range of $u$. Thus
$\Phi$ attains its minimum on $\sum u_e=0$, also when $m=1$.
Translation invariance makes this an unconstrained minimum.
Now $p_e=r/m$ exactly, so the sign rule applies.
\end{proof}

\begin{cor}[Approximation]\label{approx}
Under \eqref{rankcond}, each $b$ in the real column span has
$Ax\in b+\Lambda$ with $|x_e|\le 1/(2\tau)$.
\end{cor}
\begin{proof}
Apply Lemma~\ref{cost} with $v_e=1/\tau$ and then
Lemma~\ref{nearestL} with $q=1$ and $c=0$.
\end{proof}

\begin{cor}\label{dense}
Let $F$ be a connected graph with vertex set $S$, and let $\alpha>0$. Suppose
that for every partition of $S$ into $j\ge2$ nonempty parts at least
$\alpha(j-1)$ edges of $F$ join different parts. Then for every
$\gamma\colon S\to\RZ$ with $\gamma(S)=0$ there is a vector $u$ on the edges of $F$ with
\[
 \bd u(v)\equiv\gamma(v)\pmod1\quad(v\in S)\qquad\text{and}\qquad
 |u_e|\le\frac1{2\alpha}\quad(e\in E(F)).
\]
\end{cor}

\begin{proof}
The incidence columns on an edge set $D$ have rank $|S|-j$, where
$j$ is the number of components of $(S,D)$, as is seen by choosing
a spanning forest. All links between these components lie outside
$D$, proving \eqref{rankcond} with $\tau=\alpha$. A real lift of
$\gamma$ has integral total. Subtract that total at one vertex.
The resulting zero-sum vector lies in the column span by connectivity,
so Corollary~\ref{approx} applies.
\end{proof}

\subsection{Signs and switching}\label{sec:signed}

A signed graph $(G,\sigma)$ has signs $\sigma(e)\in\{\pm1\}$.
Write $\nu_e=1$ for a negative edge and $0$ otherwise. A walk has
the product of the signs of its edge occurrences. The negative
girth is the length of a shortest negative cycle, or infinity in
a \emph{balanced} graph, one with no such cycle. Switching at a set
reverses the signs on its cut and preserves all closed-walk signs.
In a balanced connected graph switching a spanning tree positive
makes all edges positive, by the fundamental cycles.

We write $\norm{a}$ for the distance of $a\in\RZ$ to zero.
The remark at the end of Section~\ref{sec:flows} concerns ordinary
incidence with a signature prescribing edge constraints. In
Section~\ref{sec:bidirected} the signature instead determines the
incidence matrix itself.

\section{Terminal cuts}\label{sec:terminal}

\subsection{The terminal partition and its routing form}\label{sec:two}

Give $H=(V,E)$ capacities $c_e\ge0$. For an even set of $t>0$
terminals $T\subseteq V$, let $\kappa_T$ be the least capacity of a
$T$-cut. A \emph{signing} $\varepsilon$ is $\pm1$ on $T$ and zero
elsewhere. It is balanced if $\varepsilon(V)=0$. The zero vector is
the balanced signing of the empty set.

\begin{thm}[Terminal partition]\label{disc}
If $\kappa_T>0$, there is a balanced signing $\varepsilon$ of $T$ such that
\begin{equation}\label{terminal}
 |\varepsilon(S)|\le\Bigl(2-\frac2t\Bigr)\frac{c(\delta(S))}{\kappa_T}
 \qquad\text{for every }S\subseteq V.
\end{equation}
For every even $t\ge2$ the factor $2-2/t$ is best possible, even for
plane graphs with unit capacities.
\end{thm}

By Lemma~\ref{feasible}, applied to $\frac12\varepsilon$, the inequalities
\eqref{terminal} hold for all $S$ if and only if there is a vector $h$ with
\begin{equation}\label{half}
 \bd h=\tfrac12\varepsilon,\qquad |h_e|\le\frac{t-1}{t\,\kappa_T}\,c_e
 \quad(e\in E).
\end{equation}

Contracting a dense subgraph leaves arbitrary residues on expansion,
even when all the original demands were halves. We therefore prove
a routing theorem for general residues.

For $\beta\colon V\to\RZ$ of total zero, call $S$ and $\delta(S)$
\emph{active} if $\beta(S)\ne0$. Now $T=\supp\beta$ need not have even
size. The complement of an active set is active.

\begin{thm}[Routing]\label{routing}
Let $\beta\colon V\to\RZ$ satisfy $\beta(V)=0$. Let $T$ be the set
of vertices $v$ with $\beta(v)\ne0$, let $t=|T|\ge2$, and suppose that
$\kappa=\min\{c(\delta(S)):S\text{ active}\}$ is positive. Then there is a
vector $h$ such that
\begin{enumerate}
\item $\bd h(v)\equiv\beta(v)\pmod1$ for every vertex $v$,
\item $|h_e|\le\dfrac{t-1}{t\kappa}\,c_e$ for every edge $e$,
\item $|\bd h(v)|\le\dfrac{t-1}t$ for $v\in T$, and $\bd h(v)=0$ for $v\notin T$.
\end{enumerate}
For every $t\ge2$ the number $(t-1)/t$ is best possible in \textup{(b)} and in \textup{(c)}.
\end{thm}

\begin{proof}[Deduction of Theorem~\ref{disc}]
Put $\beta=\one_T/2$, so the active cuts are precisely the $T$-cuts.
By (a) and (c) the real outflows are $\pm1/2$ on $T$ and zero elsewhere.
Thus $\varepsilon=2\bd h$ is a signing. Its total is zero and (b)
gives \eqref{half}. Example~\ref{ring} proves sharpness.
\end{proof}

\subsection{Splitting}
Splitting two links $zx,zy$ replaces them by $xy$, discarded if
$x=y$. The next lemma adapts Naserasr's argument
\cite[Lemma~14]{N} in the tradition of Lov\'asz, Mader and Zhang
\cite{Lo,Ma,Zh}.

\begin{lem}[Splitting]\label{split}
Let $H$ be a graph without loops, and let $\beta\colon V\to\RZ$ satisfy
$\beta(V)=0$. Let $Q\ge1$ be an integer such that $d(S)\ge Q$ and $d(S)\equiv Q\pmod2$
for every active set $S$.
Let $z$ be a vertex with $d(z)\ge2$
such that $\beta(z)=0$ or $d(z)>Q$. Then for every link $zx$ there is another link $zy$
such that both properties of the active sets remain true after the pair
$zx,zy$ is split. In any cyclic order at $z$ some admissible pair
is consecutive.
\end{lem}

\begin{proof}
A split lowers a cut size by two exactly when the cut separates $z$
from both $x,y$, and otherwise leaves it unchanged. Since an active
cut cannot have size $Q+1$, the only obstruction is a \emph{tight}
shore, active with cut size $Q$, containing both $x,y$ but not $z$.
Here we take the complementary shore when needed.

Fix $zx$. Suppose $A,C$ are tight, contain $x$ and omit $z$.
Put $I=A\cap C$ and $U=A\cup C$. If either were inactive, both
differences would be active by additivity. Writing $e(P,Q')$ for the
number of links between disjoint sets, we would have
\[
 2Q=d(A)+d(C)=d(A\sm C)+d(C\sm A)+2e(I,V\sm U)\ge2Q+2
\]
because $xz$ joins $I$ to $V\sm U$. Hence both $I,U$ are active,
and $2Q\le d(I)+d(U)\le d(A)+d(C)=2Q$ by submodularity.
In particular, $U$ is tight.

The union of all such shores is therefore tight if the family is
nonempty. If it contained every neighbor of $z$, we would have
$d(z)\le Q$ and hence $\beta(z)=0$. Adding $z$ to the union would
then keep it active and lower its cut size below $Q$. Choose $zy$
outside the union, or any second link when the family is empty.

If every consecutive pair were blocked, unite their tight shores
successively around the rotation. Each new shore shares a neighbor of
$z$ with the preceding union. The same argument gives a tight shore
containing every neighbor, which we have just excluded. In the plane
draw the new link in the sector between the consecutive links.
\end{proof}

\subsection{Proof of the routing theorem}

Put $a_t=(t-1)/t$. We start with unit capacities and even degrees.

\begin{prop}\label{evenrouting}
Let $H$ be a graph in which every vertex has even degree, let $\beta(V)=0$,
and let $Q\ge2$ be an even integer such that every active cut has at least $Q$
edges. Let $T$ be the set of vertices with $\beta(v)\neq0$ and $t=|T|\ge2$. Then there
is a vector $h$ which satisfies \textup{(a)} and \textup{(c)} of
Theorem~\ref{routing}, and $|h_e|\le a_t/Q$ for every edge $e$.
\end{prop}

\begin{proof}
Induct on $t$, allowing zero terminals with the zero solution.
One terminal is impossible since the total residue is zero.

\step{Reduction to a regular graph}
Delete loops with value zero. Every cut is even. Use Lemma~\ref{split}
at each nonisolated nonterminal and each terminal of degree above $Q$
until no such vertex remains. Each split reduces the edge count and
preserves even degrees. A terminal singleton is active, so every
terminal now has degree $Q$.

To undo a split, send the value on $xy$ along $xzy$, using zero
for a discarded loop. Neither the real outflows nor the edge bound
change. Ignore isolated nonterminals. Each remaining component has
total residue zero, since its cut is empty. If several remain, each
has fewer terminals and we use induction with $a_s\le a_t$. Thus we
may assume that $H$ is connected, $Q$-regular and has $V=T$.

\step{A densest part}
Choose $S$ of size at least two maximizing $\alpha=e(S)/(|S|-1)$,
where $e(S)$ counts internal edges. Taking $S=V$ shows that
$\alpha\ge Qt/(2(t-1))=Q/(2a_t)$. A partition of $S$ into $j$
nonempty parts $X_i$ has at least
\[
 e(S)-\sum_i\alpha(|X_i|-1)=\alpha(j-1)
\]
crossing links in $H[S]$. Thus $H[S]$ is connected and
Corollary~\ref{dense} routes any zero-sum residues on it with edge
bound $1/(2\alpha)\le a_t/Q$.

\step{Contraction and expansion}
Contract $S$ to a vertex with residue $\beta(S)$ and discard the
internal edges. Degrees stay even, active cuts lift unchanged and
fewer than $t$ terminals remain. Induction routes the contracted
instance with bound $a_t/Q$. On expanding $S$, subtract the outflow
already supplied at each of its vertices. The residual residues
sum to zero modulo one, so the preceding step completes the routing
inside $S$. Regularity gives $|\bd h(v)|\le Q(a_t/Q)=a_t$.
Undoing the splits restores zero outflow at each nonterminal.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{routing}]
For rational capacities choose $M$ so that all $Mc_e$ are even
integers. Replace $e$ by $Mc_e$ parallel copies. Apply
Proposition~\ref{evenrouting} with $Q=M\kappa$ and sum each bundle.
This preserves the real outflows and gives the required bound
$Mc_ea_t/Q=a_tc_e/\kappa$. For nonnegative rational approximations
to real capacities the minimum over the finite active family tends
to $\kappa>0$. Eventually all these minima are positive. The routings
are bounded and any subsequential limit works by closedness.

For sharpness take unit capacities on $K_t$ and constant residue
$1/t$. Then $\kappa=t-1$. Since real outflows sum to zero, one is
negative, hence at most $-(t-1)/t$. Some edge at this vertex has
magnitude at least $1/t=a_t/\kappa$, proving sharpness in both
(b) and (c).
\end{proof}

\subsection{A sharp plane example}

\begin{ex}[The ring]\label{ring}

For $t=2$ the singleton cut of a single edge gives equality.
For even $t\ge4$
let $r=t-1$ and join consecutive vertices of a ring
$f_1,\ldots,f_r$ by $(r-1)/2$ parallel edges. Join a hub $f_0$ once
to each rim vertex. All vertices are terminals (Figure~\ref{fig:ring}).

Every nontrivial cut has size at least $r$. Its shore avoiding $f_0$
either contains the whole rim, giving size $r$, or consists of $k\ge1$
intervals with $m$ vertices, giving $k(r-1)+m\ge r$. Thus
$\kappa_T=r$. Since $r$ is odd, two consecutive rim vertices have the
same sign. Their discrepancy is two across a cut of size $r+1$,
forcing the factor $2r/(r+1)=2-2/t$.
\end{ex}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1]
\begin{scope}[shift={(-3.6,0)}]
\foreach \i in {1,...,5}{\coordinate (f\i) at ({90-72*(\i-1)}:1.75);}
\coordinate (f0) at (0,0);
\draw[sea,densely dashed,line width=1pt,rotate=54] (1.42,0) ellipse (.42 and 1.36);
\foreach \i/\j in {1/2,2/3,3/4,4/5,5/1}{
 \draw[neg] (f\i) to[bend left=13] (f\j); \draw[neg] (f\i) to[bend right=13] (f\j);}
\foreach \i in {1,...,5}{\draw[neg] (f0)--(f\i);}
\node[vx] at (f0) {};
\foreach \i/\s/\p in {3/-/below right,4/+/below left,5/-/left}{
 \node[vx,label={[lab]\p:$f_\i\,(\s)$}] at (f\i) {};}
\node[vx] at (f1) {}; \node[vx] at (f2) {};
\node[lab,anchor=south east] at (-.2,1.8) {$f_1\,(+)$};
\node[lab,anchor=west] at (1.98,.36) {$f_2\,(+)$};
\node[slab,anchor=west] at (.1,-.02) {$f_0\,(-)$};
\node[lab,sea] at (1.55,1.62) {$S$};
\end{scope}
\begin{scope}[shift={(3.4,0)}]
\foreach \i in {1,...,5}{
 \coordinate (w\i) at ({54-72*(\i-1)}:1.8);
 \coordinate (m\i) at ({54-72*(\i-1)}:.9);}
\coordinate (h) at (0,0);
\draw[neg] (w1)--(w2)--(w3)--(w4)--(w5)--cycle;
\foreach \i in {1,...,5}{\draw[neg] (h)--(m\i)--(w\i);}
\foreach \i in {1,...,5}{\node[vx] at (w\i) {}; \node[vx] at (m\i) {};}
\node[vx] at (h) {};
\foreach \i in {1,...,5}{\node[slab] at ({90-72*(\i-1)}:1.08) {$f_\i$};}
\node[slab] at (1.95,-1.55) {$f_0$};
\end{scope}
\end{tikzpicture}
\caption{The ring of Example~\ref{ring} for $t=6$ (left). Two consecutive
vertices have the same sign, and the cut around them has six edges. On the right is its
plane dual, a wheel in which every spoke is a path of length two. All six faces
have length five.}
\label{fig:ring}
\end{figure}

\subsection{Disjoint joins with common signs}\label{sec:common}

Henceforth use unit capacities unless stated otherwise. For an even
set $T$ and integer $p\ge1$, let $\D_p(H,T)$ be the set of
$D\in\Z^V$ with
\begin{equation}\label{Dp}
 D\equiv\one_T\pmod 2,\qquad p|D(S)|\le d(S)\quad(S\subseteq V).
\end{equation}
Taking $S=V$ gives $D(V)=0$. By Lemma~\ref{feasible} the cut
inequalities alone are equivalent to
\begin{equation}\label{Dg}
 pD=\bd g\qquad\text{for some }g\colon E\to\{0,1,-1\}.
\end{equation}

\begin{prop}[Common signs]\label{joins}
Let $\varepsilon$ be a signing of $T$. Then $\varepsilon$ belongs to
$\D_p(H,T)$ if and only if $H$ contains $p$ edge-disjoint $T$-joins whose edges
can be directed in such a way that each of them has net outflow $\varepsilon(v)$ at every vertex $v$.
\end{prop}
\begin{proof}
Summing the directed joins gives \eqref{Dg} with $D=\varepsilon$.
Conversely orient the support of such a $g$ by its signs. The
constant vector $1/p$ on this support has boundary $\varepsilon$.
Lemma~\ref{round} rounds it to a binary vector with that boundary.
Its support is a $T$-join by parity. Delete it and repeat with
$(p-1)\varepsilon$ as the remaining imbalance.
\end{proof}

The common signs are essential. The three perfect matchings of
$K_4$ are disjoint $V(K_4)$-joins, but the two positive vertices
of any balanced signing would have to send six units through four
edges.
\begin{cor}\label{pack}
Let $t=|T|>0$, and let $\kappa_T>0$ be the least number of edges in a $T$-cut. Then $H$ contains
$\lfloor t\kappa_T/(2t-2)\rfloor$ edge-disjoint $T$-joins which can be directed
with a common balanced signing of $T$ as boundary.
\end{cor}
\begin{proof}
The assertion is vacuous if the floor is zero. Otherwise use
Proposition~\ref{joins}, since the signing of Theorem~\ref{disc} belongs to $\D_p(H,T)$ if
$(2-2/t)/\kappa_T\le1/p$.
\end{proof}

\subsection{Circular flows}\label{sec:flows}

For $r\ge2$ a \emph{circular $r$-flow} on $H$ is a vector $f$ with
$\bd f=0$ and $1\le|f_e|\le r-1$ for every edge. The least such $r$, if there is one, is
denoted by $\phi_c(H)$. The signs of the $f_e$ define an orientation of $H$. The
\emph{imbalance} of an orientation at a
vertex is the number of leaving edges minus the number of entering
edges. The orientation is \emph{nearly balanced} if these imbalances
have magnitude at most one.

\begin{lem}\label{toflow}
Let $D\colon V\to\Z$ be a function with $D(v)\equiv d(v)\pmod2$ for every $v$. Suppose that
$\bd h=\frac12D$ and $|h_e|\le a$ for every $e$, where $0\le a<\frac12$. Then $H$ has a
circular flow of parameter $2/(1-2a)$ whose orientation has imbalance $D(v)$ at
every vertex $v$.
\end{lem}
\begin{proof}
Set $u=\one/2-h$. Then $u_e\in[1/2-a,1/2+a]\subset(0,1)$
and $\bd u=(\bd\one-D)/2$ is integral by parity. By Lemma~\ref{round}
a binary $x$ has $\bd x=\bd u$. The circulation $u-x$ has magnitudes
in the same interval and signs $\one-2x$, of boundary $D$. Dividing
by $1/2-a$ gives maximum magnitude at most $2/(1-2a)-1$.
\end{proof}

\begin{cor}\label{oddcuts}
Suppose that every cut of odd size in $H$ has at least $\ell\ge3$ edges, and let
$t=|O(H)|$. If $t>0$, then
\[
 \phi_c(H)\le\frac{2\ell}{\ell-2+2/t} ,
\]
and there is a circular flow of this parameter for which every imbalance is $0$, $1$ or
$-1$. If $t=0$, then $H$ has a circular $2$-flow.
\end{cor}
\begin{proof}
If $t=0$, every component of $H$ has an orientation with imbalance zero, and we give every edge the
value one. If $t>0$, take $T=O(H)$. The $T$-cuts are the odd cuts. By Theorem~\ref{disc}
there is a signing $\varepsilon$ with $\bd h=\frac12\varepsilon$ and
$|h_e|\le a=(t-1)/(t\ell)$. Lemma~\ref{toflow} applies with $D=\varepsilon$, and
$2/(1-2a)=2\ell/(\ell-2+2/t)$.
\end{proof}

\begin{lem}\label{modorient}
Let $p\ge2$ be an integer, $R=2p/(p-1)$ and $D\in\Z^{V(H)}$.
Then $D\in\D_p(H,O(H))$ if and only if $H$ has a circular
$R$-flow with imbalance $D$. For odd $p$ this is also
equivalent to an orientation of imbalance $pD$.
\end{lem}
\begin{proof}
Given $D\in\D_p(H,O(H))$, use $h=g/(2p)$ from \eqref{Dg} in
Lemma~\ref{toflow} with $a=1/(2p)$. Conversely, for such a flow $f$,
the vector
$h=\operatorname{sgn}(f)/2-f/R$ has boundary $D/2$ and
$|h_e|\le1/(2p)$, giving the cut bounds. The imbalance at each vertex has the parity of its degree.

For odd $p$, take $g$ from \eqref{Dg}. Its nonzero edges, directed by
their signs, give imbalance $pD$. The remaining degrees are even
since $pD(v)\equiv d(v)\pmod2$, so orient the remaining edges
Eulerianly. Conversely an orientation of imbalance $pD$, for integral
$D$, gives the required parity and cut bounds by summation.
\end{proof}

\begin{rem}[Signed graphs]
Li, Naserasr, Wang and Zhu \cite{LNWZ} define circular flows of mono-directed signed graphs.
In the notation of \cite{N}, divided by $r$, such a flow is a function $b\colon E\to\RZ$ with
$\bd b=0$ and $\norm{b_e-\frac12\nu_e}\le\frac12-\frac1r$ for every edge. Let
$T$ be the set of vertices of odd degree in the negative subgraph. The $T$-cuts are the
cuts with an odd number of negative edges. If each of them has at least $\ell\ge2$ edges
and $t=|T|>0$, then Theorem~\ref{disc} gives the solution $b=\frac12\nu-h$
with $r=2\ell/(\ell-2+2/t)$, using $h$ from \eqref{half}. For $\ell\ge3$ this refines
the bound of \cite[Theorem~1]{N}. It is
also better than the bound $2\ell/(\ell-2+1/|E|)$ of \cite[Remark~17]{N},
because every terminal has degree at least $\ell$, so that $t\ell\le2|E|$ and $2/t\geq \ell/|E|$.
\end{rem}

\section{Prescribed boundaries and spanning trees}\label{sec:presc}

A vector $x\in\{0,\pm1\}^E$ records both a signed value and a choice of
support $\supp x=\{e:x_e\ne0\}$. Since the two signs agree modulo two,
\begin{equation}\label{suppar}
 \bd x\equiv\one_{O(\supp x)}\pmod2 .
\end{equation}
For odd $p$, prescribing $\bd x$ modulo $p$ and the odd-degree set of
the support amounts to prescribing a single boundary modulo $2p$.
Thus the modulus doubles, but the edge values need only be
$0,1,-1$. We first ask how many crossing edges ensure that all
such prescriptions are possible.

\subsection{Two partition conditions}\label{sec:trees}

With $p$ disjoint spanning trees, Corollary~\ref{dense} and
Lemma~\ref{round} give every zero-sum boundary modulo $2p$ using
$0,\pm1$. We can save one crossing edge in each partition with
at least three parts. The same proof gives the corresponding
sign result from \cite{SMrev}.

\Needspace{12\baselineskip}
\begin{thm}[Partition conditions]\label{trees}
Fix an integer $p\ge2$ and one row of the table. Suppose every nontrivial cut
of $H$ has at least the indicated size, and every partition into
$j\ge3$ nonempty parts has at least the indicated number of crossing
links. Then every zero-sum boundary modulo the stated modulus is
realized using the stated values.
\[
\begin{array}{c|cc|cc}
 &\text{cut size}&\text{crossing links}&\text{modulus}&\text{values}\\ \hline
 \textup{(a)} &p&p(j-1)-1&2p&0,\pm1\\
 \textup{(b)}\ \text{($p$ odd)}&p-1&p(j-1)-2&p&\pm1
\end{array}
\]
\end{thm}
\begin{proof}
In (a) write $x=y-\one$ with $0\le y_e\le2$. In (b) write
$x=2y-\one$ with $0\le y_e\le1$. Since two is invertible in (b),
both problems ask for integral $y$ in $[0,L]^E$ realizing an arbitrary
zero-sum boundary modulo $q=pL$, with $L=2,1$ respectively. Put
$a=2/L$. Then $p+1-a$ parallel links already realize every demand
on two vertices, since their totals run from zero to at least $q-1$.

Discard loops and take a counterexample of minimum order. A nontrivial
connected subgraph realizing every demand can be contracted. The
partition hypotheses pass to the contraction, and after solving there
the residual demand on the subgraph sums to zero modulo $q$. Thus every
pair has at most $p-a$ links, and the graph has at least three vertices.

By the singleton partition choose a smallest set of $s+1\ge3$ vertices
inducing $m\ge ps-a$ links. It induces a connected graph, since
otherwise summing over its components gives at most $p(s-1)<ps-a$
links. Every smaller component of positive rank $i<s$ has at most
$pi-a$ links, by the pair bound for $i=1$ and by minimality otherwise.
Its density per unit rank is at most $p-a/i<m/s$. Summing over the
components of a subgraph proves strict density for every nonempty
sublist of rank less than $s$. Proper sublists of full rank also
satisfy it.

On this induced graph lift any demand to an integral vector of total
zero. Apply Lemma~\ref{nearestL} to ordinary incidence with this lift,
$q=pL$ and $c=L\one/2$. Choose distinct vertex weights increasing
along a two-edge path. The resulting $Y$ has integral boundary $h$
in the required class and
\[
 |Y_e-L/2|\le pLs/(2m)\le L/2+1/m .
\]
Let $d^+(S)$ count links directed out of $S$ in the reference
orientation. Thus $h(S)-Ld^+(S)\le d(S)/m\le1$. Positive excess
is integral and forces equality throughout. Every edge would then
cross the cut at its extreme value in the outward direction. The
sign rule puts the higher weight at the end in $S$ on every edge,
impossible on the increasing path whose vertices alternate between
sides.

Consequently $h(S)\le Ld^+(S)$ for every $S$. Taking complements
gives $|(h-\bd c)(S)|\le Ld(S)/2$. Lemma~\ref{feasible} and translation
by $c$ give a real solution in $[0,L]^E$, and Lemma~\ref{round}
makes it integral. This subgraph can therefore be contracted, a
contradiction.
\end{proof}

For $p=1$ the conclusion of (a) holds on any connected graph by
taking a join. For $p\ge2$ a triangle with multiplicities $p-1,p-1,1$
meets (a) but has only $2p-1$ edges. A cut of size $p-1$ cannot
suffice in (a), since it permits only $2p-1$ totals.

\begin{ex}[Sharpness for every $p\ge2$]\label{sharp}
Take a four-cycle and replace its successive edges by bundles of sizes $p-1,p-1,p-1,1$.
Every cut has size at least $p$. The singleton partition has $3p-2$ crossing links,
while each three-part partition has at least $2p-1$. The graph is two links short of a
packing. Adding one link to each of the first two bundles gives $p$ disjoint spanning
trees, each using one link from each of those bundles and one from the last two combined.

In the original graph direct the bundles cyclically and work modulo $2p$. Put
$(c_1,c_2,c_3,c_4)=(p+1,p,p-1,0)$ and prescribe $c_i-c_{i-1}$ at the vertex with
outgoing bundle $i$, with indices cyclic. The bundle totals must be $t+c_i$ for a
common $t$. The last bundle forces $t\in\{-1,0,1\}$. Each bundle of size $p-1$ misses
exactly the residue $p$, so the first three bundles exclude $-1,0,1$, respectively.
Thus two missing links can already prevent realization.
\end{ex}

\Needspace{7\baselineskip}
\topic{Cycles of bundles}
For a cycle of bundles of arbitrary positive sizes $l_i$ the worst possible number of
feasible common shifts, over all zero-sum prescribed boundaries, is
\[
                 \max\left(0,\ 2p-\sum_i(2p-2l_i-1)_+\right).
\]
Indeed the $i$th bundle excludes an interval of $(2p-2l_i-1)_+$ consecutive residues of
$t$. The union bound is sharp because the offsets $c_i$ can place these intervals
consecutively around the circle, with the demanded boundary then given by their
successive differences. This counts distinct vectors of bundle totals modulo $2p$. Each
may be realized in several ways.

\subsection{Extending partial assignments modulo three}
For odd $p$, Theorem~\ref{trees}(a) and the Chinese remainder theorem
allow any zero-sum boundary modulo $p$ and any even set $T$ as
$O(\supp x)$. At $p=3$ a full packing also lets us prescribe the
values off the packing and signs on part of a fixed tree.

\begin{cor}\label{tree}
Let $D$ be the union of three edge-disjoint spanning trees of $H$,
and $U=E(H)\sm D$. There is a spanning tree $R\subseteq D$ with
the following property. Write $J=D\sm R$. For any even $T$,
any zero-sum $\beta$ modulo three and any $u\in\{0,\pm1\}^U$,
take the unique subset $R_u$ of $R$ with
\[
 O(R_u)=T\triangle O(J)\triangle O(\supp u).
\]
Assign $u$ on $U$, arbitrary signs on $R_u$ and zero on $R\sm R_u$.
These assignments extend by signs on $J$ to a vector $x$ with
$\bd x\equiv\beta\pmod3$ and $O(\supp x)=T$. Thus there are at least
$\sum_u2^{|R_u|}\ge3^{|U|}$ solutions.
\end{cor}
\begin{proof}
For a single vertex take $R=J=\varnothing$. Otherwise delete one
row of the incidence matrix and write $b_e$ for the reduced columns,
$r=|V(H)|-1$. By \cite[Proposition~2.7]{SM} applied to $D$, one can
choose $R$ so that in $\mathbb F_3$
\[
 C=[z_1^2\cdots z_r^2]\prod_{e\in J}(b_e^{\mathsf T}z)\ne0 .
\]
Successively deciding the edge at each leaf gives the unique join
$R_u$ in $R$. The support now has the required parity provided every
edge of $J$ is used.

For the remaining boundary $\gamma$ in the retained rows, consider
the indicator polynomial of \cite[Lemma~2.1]{SM},
\[
 P(X)=\prod_{i=1}^r\Bigl(1-
       \Bigl(\sum_{e\in J}(b_e)_i X_e-\gamma_i\Bigr)^2\Bigr).
\]
Since $|J|=2r$, the coefficient of $\prod_{e\in J}X_e$ is
$(-2)^r C$, by assigning two edges to each row in either order.
Summing $P(X)\prod_{e\in J}X_e$ over all sign vectors gives
$2^{2r}(-2)^r C\ne0$. Indeed only monomials odd in every variable
survive, and the degree bound leaves just the indicated monomial.
Thus some signs solve every retained equation. The omitted one
follows by zero sum. Distinct assignments off $J$ give distinct
solutions.
\end{proof}

\Needspace{14\baselineskip}
\section{Signed boundaries and integer flows}\label{sec:bidirected}

We now allow the two incidences of an edge to have the same sign.
For ordinary incidence the integer lattice consists of all zero-sum
vectors on a connected graph. A negative cycle changes that lattice,
and the total of a boundary becomes relevant to the choice of lift.

\subsection{Bidirected incidence and the lattice criterion}

Let $(G,\sigma)$ be a connected signed graph. Its bidirected incidence
matrix $A$ has columns, up to sign,
\[
\begin{array}{c|cccc}
 e&\text{positive link }uv&\text{negative link }uv&\text{negative loop at }u&\text{positive loop}\\ \hline
 A_e&\mathbf e_u-\mathbf e_v&\mathbf e_u+\mathbf e_v&2\mathbf e_u&0 .
\end{array}
\]
Here $\mathbf e_v$ is the unit vector at $v$. Switching negates
the corresponding rows and boundary coordinates. Reversing an
edge negates its column and its variable. Identity \eqref{suppar}
still holds with $Ax$ in place of $\bd x$.

Write $\lambda=\lambda(G)$ for the minimum of $d(S)$ over
nonempty proper $S\subset V$, with value infinity on one vertex. The frustration index
$\varphi=\fr(G)$ is the minimum number of negative edges after
switching, equivalently the minimum number of deletions to achieve
balance. Unless specified otherwise, use a switching attaining this
minimum and normalize negative columns to sum two. Thus
\begin{equation}\label{total}
             \tfrac12\sum_v(Ax)_v=\sum_{e\text{ negative}}x_e .
\end{equation}
At least half the links of every cut are positive, since switching
the shore cannot reduce $\varphi$. The positive edges therefore
span a connected graph and their columns generate the zero-sum
integer lattice. A negative column adds a vector of sum two. Hence
\[
 \Lambda=A\Z^E=
 \begin{cases}
 \{b\in\Z^V:b(V)=0\} &\text{if $G$ is balanced},\\
 \{b\in\Z^V:b(V)\text{ is even}\} &\text{otherwise}.
 \end{cases}
\]
In the latter case changing one coordinate by $2p$ preserves
the residue modulo $2p$ but changes the class modulo $2p\Lambda$.

Two sets are \emph{anticomplete} if they are disjoint and no link
joins them.
A \emph{frame basis} is a maximal independent set of columns of $A$.
Fix an integer $p\ge1$ and an even vertex set $T$. A nonempty proper shore $R$
is \emph{eligible} if $G[R]$ is connected and unbalanced and
$|R\cap(T\triangle O(G))|$ is odd. Among shores of cut size $2p$, let $k$ be the largest number
of pairwise anticomplete eligible shores and $h_0$ the largest number
of disjoint shores inducing balanced subgraphs. Both counts are zero
if $\lambda\ge2p+1$.

\room{15\baselineskip}
\begin{thm}[A prescribed lattice class]\label{class}
Let $b\in\Lambda$ and $T=\{v:b_v\text{ is odd}\}$. Suppose
$\lambda\ge2p$ and at least one of the following holds.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\varphi\le p+1$.
\item There are no three pairwise anticomplete eligible shores of
any cut size.
\item $k+p h_0<4p+2$.
\item $h_0=0$ and $k\le4p+2$.
\end{enumerate}
One may replace these hypotheses, including the cut bound, by $p$
disjoint frame bases and the absence of two anticomplete eligible shores.

Then there is an $x\in\{0,\pm1\}^E$ with $Ax\in b+2p\Lambda$ if and
only if some integer $s$ satisfies
\begin{equation}\label{scond}
          |s|\le\varphi,\qquad s\equiv b(V)/2\pmod{2p}.
\end{equation}
\end{thm}

\Needspace{9\baselineskip}
\begin{thm}[Simultaneous prescriptions]\label{presc}
Let $p\ge3$ be odd and $T$ an even vertex set. Under any of
the hypotheses of Theorem~\ref{class} for this $T$,
the following are equivalent.
\begin{enumerate}
\item Every $\beta\in A(\Z/p)^E$ admits an $x\in\{0,\pm1\}^E$ with
$Ax\equiv\beta\pmod p$ and $O(\supp x)=T$.
\item $G$ is balanced or $\varphi\ge(p-1)/2$.
\end{enumerate}
\end{thm}
\begin{proof}[Deduction from Theorem~\ref{class}]
Assume (b). Choose $b$ congruent to $\beta$ modulo $p$ and to
$\one_T$ modulo two. Its total is even. In the balanced case
the total is divisible by $2p$, so adjust one entry by a multiple
of $2p$ to make the total zero. Otherwise such adjustments put
$b(V)/2$ in $[-(p-1)/2,(p-1)/2]$. In both cases $b\in\Lambda$ and
\eqref{scond} holds with $s=b(V)/2$. Theorem~\ref{class} gives (a).

Conversely, in the unbalanced case every residue vector belongs to
$A(\Z/p)^E$ since it has an integer lift of even total. Under (a),
half the total of $Ax$ therefore takes all $p$ residues, whereas
\eqref{total} allows at most $2\varphi+1$. This gives (b).
\end{proof}

For $p=3$, condition (iv) permits fourteen pairwise anticomplete
eligible six-edge shores if $h_0=0$. When $h_0=1$, condition (iii)
permits ten. Condition (ii) instead controls shores of all sizes.

\subsection{Rounding at a fixed boundary}\label{sec:integral}

The factor argument of Han, Li, Lu and Luo \cite[Section~3]{HLLL}
extends to a box of arbitrary integral bounds. We include the
derivation, following the revised manuscript \cite{SMrev}. A cut
is \emph{doubly unbalanced} if both induced shores are unbalanced.

Let $l,u$ be integral with $l_e<u_e$, let $h\in\Lambda$ and suppose
$AX=h$ for some $l\le X\le u$. For $\eta\in\{0,\pm1\}^V$ put
\[
 d_e=A_e^\trp\eta,\qquad
 D(\eta)=\max_{l\le y\le u}\eta^\trp(Ay-h).
\]
A component $R$ of the graph induced by $\{\eta=0\}$ has $d_e\ne0$
on its cut. Fix each such edge at its maximizing endpoint $y_e^*$,
equal to $u_e$ for $d_e>0$ and $l_e$ otherwise. Count $R$ if
$(h-Ay^*)(R)$ is odd. Integral choices away from this cut do not
affect the parity.

\begin{lem}[Rounding obstruction]\label{bidirected}
If the box contains no integral solution at $h$, some $\eta$ has
$\ell\ge2$ counted components $R_1,\ldots,R_\ell$, all unbalanced,
and with $\gamma_e=\min\{X_e-l_e,u_e-X_e\}$,
\begin{equation}\label{factor}
 \sum_{i=1}^{\ell}\ \sum_{e\in\delta(R_i)}\gamma_e
 \ \le\ \sum_e\gamma_e |d_e|\ \le\ D(\eta)\ \le\ \ell-2 .
\end{equation}
In particular, rounding is possible if the margins sum to at least
one on every doubly unbalanced cut.
\end{lem}
\begin{proof}
The first inequality uses disjointness of the cuts, since distinct
zero components are anticomplete. The second follows by moving each
coordinate of $X$ to its maximizing endpoint. Once the last inequality
is proved, $\ell\ge2$, and every counted shore has another unbalanced
component in its complement. This proves the rounding criterion.

\step{Reduction to a factor}
Shift by $l$ to get upper bounds $L=u-l$ and target $h'=h-Al$.
Complementing a variable in $[0,L_e]$ reverses its column and
translates $h'$ accordingly. We may therefore use the column signs
in the table at the start of Section~\ref{sec:bidirected}. Ignore
zero columns. Start the degree demand $f$ at $h'$ and for each of
$L_e$ copies use the following construction.
\begin{itemize}
\item For $\mathbf e_i-\mathbf e_j$ insert a path $i\,a\,j$ with
$f(a)=1$ and add one to $f(j)$. Choosing $ia$ represents one and
choosing $aj$ represents zero.
\item For $\mathbf e_i+\mathbf e_j$ insert $ij$. For $2\mathbf e_i$
insert a triangle at $i$ with both new demands one. Selecting the two
edges incident to $i$ represents one and the opposite edge represents
zero.
\end{itemize}
Thus an $f$-factor is equivalent to an integral solution. Real
feasibility ensures $0\le f\le\deg$ by distributing each shifted value
among its copies fractionally. The total demand is even since $h\in\Lambda$ and each
gadget changes it by an even number.

\step{Removing the auxiliary vertices}
By the factor theorem \cite{Lov}, failure gives disjoint $S,U$ with
\[
 f(S)+\deg(U)-f(U)-e(S,U)\le o-2,
\]
where $\deg(U)$ sums degrees and $o$ counts the remaining components
$C$ with $f(C)+e(C,U)$ odd. The gap is even by the parity of the
total demand. Move any auxiliary vertex from $S$ or $U$ into the
remainder. If it has $j=0,1,2$ neighbors in the opposite set, the
left side changes by $j-1$. The new component merges at most $2-j$
old components. It adds $1+j$ modulo two to their combined parity,
using degree two also when the moved vertex was in $U$.
Thus the change in $o$ is at least $-1,0,1$, respectively.
The inequality survives until $S,U$ contain only original vertices.

Put $\eta=\one_U-\one_S$. Cancel one on both sides for each isolated
path midpoint with both ends in $S$ or both in $U$. The left side
becomes
\[
 -\eta^\trp h'+\sum_e L_e(d_e)_+=D(\eta)
\]
in the shifted coordinates. Indeed a positive link contributes
$\one_U(i)+\one_S(j)$ per copy before cancellation. A negative link
contributes $(\eta_i+\eta_j)_+$, also valid for a negative loop.
The remaining odd count is exactly the residual parity above. An
internal path adds two to the demand including its head correction.
At a cut path the midpoint, the correction and the edges to $U$
contribute $\one_{\{d_e>0\}}$ modulo two. A cut negative link has
the same contribution, and detached loop auxiliaries have even total.

\step{Removing balanced components}
If a counted component is balanced, let $\xi$ be its switching signs
extended by zero elsewhere. Passing to $\eta\pm\xi$ changes $D$ by
opposite odd integers. Indeed, internal coefficients stay zero and
cut coefficients cannot change sign strictly, so the old maximizing
endpoints still work. The change is $\pm\xi^\trp(Ay^*-h)$, odd by
the counting rule. Choose the decrease. The count falls by one and
all other zero components are unchanged. Iteration proves \eqref{factor}.
\end{proof}

\subsection{Proof of the lattice criterion}\label{sec:proofs}

\begin{proof}[Proof of Theorem~\ref{class}]
Necessity follows from \eqref{total} since every vector in
$2p\Lambda$ has total divisible by $4p$. We prove sufficiency.

\step{The positive subgraph}
Whenever the positive spanning graph satisfies Theorem~\ref{trees}(a),
choose the negative-edge values in $\{0,\pm1\}$ to sum to the integer
$s$ of \eqref{scond}. The remaining target has total divisible by $4p$,
and total zero in the balanced case. Solve it modulo $2p$ on the
positive graph. The difference divided by $2p$ has even total, zero
in the balanced case, so it belongs to $\Lambda$. This distinction
ensures the required lattice class.

This proves the case $p=1$ by connectivity of the positive subgraph. Under (i), every cut
has at least $p$ positive links. A partition into $j\ge3$ parts
has at least $pj-\varphi\ge p(j-1)-1$ positive crossing links.
Thus Theorem~\ref{trees}(a) applies.

\step{Real feasibility and the packing alternative}
Each of $p$ disjoint bases contributes at least $r-r(F)$ columns
outside $F$. Under the alternative packing hypothesis we therefore
have \eqref{rankcond} with $\tau=p$. By Corollary~\ref{approx} applied
to $b/(2p)$, and scaling by $2p$, we obtain $AX=h\in b+2p\Lambda$
with $|X_e|\le1$. In this box the counted components in
Lemma~\ref{bidirected} meet $T\triangle O(G)$ oddly, because every
cut variable is fixed to a sign. Failure would give two anticomplete
eligible shores. This proves the packing alternative.

For the remaining cases $\lambda\ge2p$ and $\varphi\ge p+2$.
In particular $G$ is unbalanced. By the lattice description applied
componentwise, $r-r(F)$ equals the number of balanced components
of $(V,F)$, including isolated vertices. If there are at least two
components, counting their cuts gives \eqref{rankcond} with $\tau=p$.
For a connected balanced spanning subgraph at least $\varphi$ edges
were deleted. Thus the same bound holds for every $F$.

\step{Allowing a loss on some edges}
For $0\le v_e\le1/p$ take $t$ from Lemma~\ref{cost}.
Lemma~\ref{nearestL} with $q=2p$ and $c=0$ gives
$AX=h\in b+2p\Lambda$ with $|X_e|\le pt_e\le1$. If rounding fails,
\eqref{factor} yields an anticomplete family of eligible shores with
\begin{equation}\label{family}
 2\le\sum_{i=1}^{\ell}\left(1-\sum_{e\in\delta(R_i)}(1-pv_e)\right)
       +p\Delta(v).
\end{equation}
Indeed the cuts are disjoint, so the total lost margin is at most
$p\sum_e(t_e-v_e)_+$.

Set $v_e=2/(2p+1)$. Then $(2p+1)\Delta(v)\le h_0$. For a disconnected
$(V,F)$ each balanced component $C$ contributes $d(C)$ to the count
of $2|E\sm F|$, and two more if $G[C]$ is unbalanced, since an internal
edge was deleted. Each contributes at least $2p+1$ except at most
$h_0$ components contributing $2p$. The connected case follows from
$\varphi\ge p+2$. Positive terms in the sum in \eqref{family} are each
$1/(2p+1)$ and there are at most $k$. This proves (iii).

\step{When equality is possible}
We treat (ii) and (iv) by induction on the order. Set $a=2p$ in (ii)
and $a=2p+1$ in (iv). Every nonempty proper balanced induced shore
has cut at least $a$. Suppose such a shore $P$ with at least two
vertices has cut exactly $a$. It is connected since two components
would contribute at least $2a$. Switch it positive. A partition of
$P$ into $j$ parts has at least $(aj-a)/2$ internal crossing links
by summing the cuts of its parts. Thus $G[P]$ contains $p$ disjoint
spanning trees \cite{NWT,Tutte}.

Contract $P$, adding its target rows. The quotient retains the cut
lower bounds and is unbalanced. Its frustration cannot decrease
since any switching lifts. Balanced and unbalanced induced shores
lift with the same status, since $P$ is connected and positive.
Eligibility also lifts, as the new target parity and degree parity
are the respective sums on $P$. Consequently the same alternative
holds in the quotient. Since $\varphi\ge p+2$, condition \eqref{scond}
is automatic there in a minimizing switching. Solve by induction and
complete the residual zero-sum target modulo $2p$ on $P$ by
Theorem~\ref{trees}(a). Summing the switched rows preserves the total
of the divided discrepancy, so it remains even. Switching back
preserves lattice membership.

Remove positive loops. We may now assume no nonsingleton balanced
induced shore has cut exactly $a$. For every nonempty proper $F$,
\[
 |E\sm F|>(a/2)(r-r(F)).
\]
Indeed, in the disconnected case equality in the component count
would require all components balanced with no missing internal edges,
each inducing a balanced graph with cut exactly $a$. They would all
be singletons, forcing $F$ empty. A component balanced in $F$ but
unbalanced in $G$ contributes at least $2p+2>a$ including a missing
internal edge. The connected case follows from the frustration bound.

At $F=\varnothing$ we have $m=|E|\ge ar/2$. If the inequality is
strict, choose $\tau>a/2$ in \eqref{rankcond}. Corollary~\ref{approx}
and scaling give a real solution with margin strictly larger than
$\gamma=1-2p/a$. In both cases
\[
 \sum_i (1-\gamma d(R_i))\le 2 .
\]
In (ii) there are at most two terms. In (iv) only size-$2p$ cuts can contribute
positively, at most $k$ of them and each by $1/(2p+1)$.
Thus strict margin contradicts \eqref{factor}.

\step{Choosing among nearest points}
If $m=ar/2$, the strict inequalities on nonempty proper $F$ give
strict density. Apply Lemma~\ref{nearestL} with its sign rule.
The margin is at least $\gamma$. Failure forces equality in
\eqref{factor} with this common margin. In particular, whenever
$d_e\ne0$, the coordinate $X_e$ is at the extreme of absolute value
$2p/a$ toward the maximizing endpoint. Hence $d_e$ has the sign of
$A_e^\trp w$.

To exclude two unbalanced zero components we use the following choice
of $w$ from \cite{SMrev}.
If no two negative cycles are vertex-disjoint, the conclusion is immediate.
Otherwise choose a negative cycle $C$ and a component $K$ of
$G-V(C)$ with $|K|$ as large as possible. Take $v\in C$ adjacent
to $K$. The graph outside $K\cup\{v\}$ is balanced. Deleting a negative cycle there
would leave $K$ and $v$ in a larger component.

Root a spanning tree at a neighbor $u$ of $v$ along $C$, including
the path $C-uv$ and a tree of $K$ reached through $v$. For a loop
take $u=v$. Switch the tree positive and choose distinct positive
weights $w$ increasing away from the root. The closing edge is negative.
The sign condition forces $\eta$ to be nondecreasing down the tree.
If $\eta_u\ge0$, all zeros, if any, are connected to the root.
If $\eta_u=-1$, the closing edge forces $\eta_u+\eta_v\ge0$,
so $v$ and all of $K$ have value one. All zeros then lie in a balanced
graph. Neither case permits two unbalanced zero components.
\end{proof}

\subsection{Integer and circular flows}

When $T=O(G)$ there are no eligible shores. Condition (ii) therefore
applies at $\lambda\ge2p$. We obtain the following integer form of
the circular flow bound of \cite[Theorem~1.1]{CF}. A bidirected
circular $r$-flow is a real vector $f$ with $Af=0$ and
$1\le |f_e|\le r-1$.

\begin{cor}[Three magnitudes]\label{magnitudes}
Let $p\ge3$ be odd and $\lambda\ge2p$. There is an integer flow with
all magnitudes in $\{p-1,p,p+1\}$ if and only if $\varphi$ is even
or $\varphi\ge p$.
\end{cor}
\begin{proof}
For such a flow the sum over negative edges vanishes by
\eqref{total}. Replacing each value there by the nearer of $\pm p$
changes the sum by at most $\varphi$. For odd $\varphi$ the new sum
is an odd multiple of $p$, so $\varphi\ge p$.

Conversely put $b=-pA\one$. Its odd set is $O(G)$ and $b(V)/2=-p\varphi$.
Thus \eqref{scond} holds with $s=0$ for even $\varphi$ and $s=p$
otherwise. Take $x$ from Theorem~\ref{class} and let $y=p\one+x$.
Then $Ay/(2p)\in\Lambda$. In $[0,1]^E$ the vector $y/(2p)$ has
margin at least $(p-1)/(2p)$. Each counted cut in Lemma~\ref{bidirected} would have total margin
at least $p-1$. Thus there is a binary
$z$ with $Az=Ay/(2p)$, and $f=y-2pz$ works.
\end{proof}

Dividing by $p-1$ yields a circular $2p/(p-1)$-flow.
If this is the least circular parameter, \cite[Theorem~1.3]{CF}
even gives an integer flow with magnitudes $(p-1)/2,(p+1)/2$.

For $p=3$ the middle magnitude can be omitted under the hypotheses
of Corollary~\ref{magnitudes} whenever the flow exists. Its existence
makes the graph flow-admissible, so \cite[Theorem~1.3]{SM} gives a
nowhere-zero integer $3$-flow. Doubling gives magnitudes two and four.

\begin{prop}[Correction on the positive subgraph]\label{positive}
In any switching with connected positive spanning subgraph $H$,
write $A=(B_H,A_N)$, with $B_H$ ordinary incidence and each
negative column on $N$ of sum two. Suppose $0<a\le1/2$ and $a\,d(R)\ge1$ for every
doubly unbalanced cut. Take $y\in\R^N$ of sum zero with $a\le|y_e|\le1-a$. Put
\[
 \beta=B_H\one/2+A_Ny\pmod1,\qquad s=|\supp\beta|.
\]
If $s=0$, or if the smallest $\beta$-active cut in $H$ has size
$\kappa$ with $(s-1)/(s\kappa)\le1/2-a$, then $G$ has a bidirected
circular $1/a$-flow.
\end{prop}
\begin{proof}
The residue total is zero. Route $\beta$ in $H$ by
Theorem~\ref{routing}, using $h=0$ when $s=0$. Put
$X_H=\one/2-h$ and take $X_N$ congruent to $y$ modulo one in
$[a,1-a]^N$. Then $X\in[a,1-a]^E$. The vector $B_HX_H+A_Ny$ is
integral of sum zero, so belongs to $B_H\Z^{E(H)}$. Replacing $y$
by $X_N$ thus gives $AX\in\Lambda$. By Lemma~\ref{bidirected} a
binary $z$ has $Az=AX$, and $(X-z)/a$ is the desired flow.
\end{proof}

For even $|N|$ take equally many $1/2$ and $-1/2$, giving
$\beta=\one_{O(G)}/2$ modulo one. In particular, if every doubly unbalanced cut has size at least three
and every $O(G)$-cut in $H$ has size at least six, one can take
$a>1/3$ and obtain a circular parameter strictly below three. For $|N|=2j+1\ge3$ the
choice of $j+1$ entries $j/|N|$
and $j$ entries $-(j+1)/|N|$ illustrates the use of general residues.

\section{Flows from disjoint frame bases}\label{sec:residual}

We retain the notation of Section~\ref{sec:bidirected} and assume
throughout this section that the signed graph is connected.

\subsection{Zero edges at the packing threshold}

For odd $p\ge3$ the signed modular Nash--Williams conjecture
\cite[Conjecture~1.1]{SM} asks whether $p$ disjoint frame bases
suffice to realize every $\beta\in A(\Z/p)^E$ by signs on all
edges. The case $p=3$ follows from \cite[Theorem~1.2]{SM}.
The obstruction in \cite[Theorem~1.5]{CF} locates negative cycles in
a hypothetical counterexample. Here we locate the zeros of a
partial realization for each boundary, without a connectivity bound.

Recall two elementary facts about a cycle. Switching a spanning
path positive leaves a closing edge of the cycle's sign.
For a positive cycle the incidence columns are dependent.
For a negative one, replace one row of its cycle matrix by the
row sum. Only the closing edge contributes, with entry $\pm2$.
The remaining minor is a reduced tree matrix, so the determinant
is $\pm2$. This includes loops. Moreover on
a negative cycle $C$, for any $v\in C$, we can choose signs $y_e$
on $C$, zero elsewhere, with
\begin{equation}\label{cyclemove}
                        Ay=\pm2\mathbf e_v .
\end{equation}
Propagate the signs to cancel at each other vertex. Independence
prevents cancellation at $v$, and reversal gives either sign.

\begin{thm}[Residual negative cycles]\label{residual}
Suppose $p\ge3$ is odd and $G$ contains $p$ edge-disjoint frame
bases. For $\beta\in A(\Z/p)^E$ choose any $s\in\Z^E$ with all
entries odd and $As\equiv\beta\pmod p$. There is an
$x\in\{0,\pm1\}^E$ with $Ax\in As+2p\Lambda$ for which
\begin{enumerate}
\item the zero edges form an even number of vertex-disjoint negative
cycles, so $O(\supp x)=O(G)$, and
\item on every path joining distinct zero cycles with interior off
all zero cycles, some internal vertex receives two equal contributions
from the path edges.
\end{enumerate}
In particular no link joins distinct zero cycles.
\end{thm}
\begin{proof}
An odd lift $s$ exists by adding $p$ to even entries of any lift.
Moreover the class $As+2p\Lambda$ is independent of this choice.
For two odd lifts $s,s'$, the vector $z=A(s-s')/(2p)$ is integral
by parity and the congruence modulo $p$. By \eqref{total},
$pz(V)$ is the sum of $s_e-s'_e$ over negative edges. This is even,
and zero if $G$ is balanced. Since $p$ is odd, $z\in\Lambda$.

Every basis has at least $r(E)-r(F)$ members outside $F$, giving
\eqref{rankcond} with $\tau=p$. Apply Corollary~\ref{approx} to
$As/(2p)$ and multiply by $2p$. This gives $h\in As+2p\Lambda$
attained in $[-1,1]^E$. Choose an extreme point $x$ at this $h$.

The columns on $F_0=\{e:|x_e|<1\}$ are independent, since a dependence
would permit perturbations in both directions. Since $h\equiv A\one\pmod2$,
the residual demand after subtracting the contributions outside
$F_0$ is integral and has the parity of the degree in $F_0$ at
each vertex. Degree one
would force an odd integer strictly between $-1$ and $1$.
Each component containing an edge therefore has minimum degree two and,
by independence, at most as many edges as vertices. It must be a
negative cycle. Its contribution at each vertex is even of magnitude
less than two, hence zero. Independence forces $x_e=0$ on $F_0$.

By \eqref{total}, the sums of $x$ and $s$ over the negative edges
agree modulo $2p$. Comparing parities shows that an even number of
negative edges have value zero. Each zero cycle contains an odd
number of them, proving (a).

At this same $h$, minimize the number of cycles among solutions
satisfying (a). If a path violates (b), negate its entries. All
are signs, so the only changes of boundary are $\pm2$ at its two
ends. Cancel both changes by filling the two cycles using
\eqref{cyclemove}. This removes two cycles, a contradiction.
A single link would also violate (b).
\end{proof}

\begin{ex}[Changing the integral boundary]\label{liftchange}
One boundary in this class can force zeros while another admits
signs everywhere. Direct $p$ positive links from $w$ to each of
$u,v$, and add $p$ negative loops at each of $u,v$
(Figure~\ref{fig:bundles}). A link of each bundle and one loop
at $u$ form a basis, so there are $p$ disjoint bases.

Take $h=(p-2,2p,p-2)$ in the order $u,w,v$. In every solution of
$Ax=h$ in $\{0,\pm1\}^E$, the demand at $w$ forces $x_e=1$ on every link.
Each loop bundle must sum to $p-1$, forcing a zero by parity.
One zero per bundle suffices, with all remaining values one.
Replacing the zeros by $p$ gives an odd vector $s$ with
$As-h=2p(\mathbf e_u+\mathbf e_v)\in2p\Lambda$.
Yet reversing the $wv$ bundle and using signs summing to $-1$ on
each loop bundle gives the boundary
$h-2p(\mathbf e_u+\mathbf e_w)$ with no zeros in the same class.
\end{ex}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1]
\coordinate (u) at (-3,0); \coordinate (w) at (0,0); \coordinate (v) at (3,0);
\foreach \b in {-26,0,26}{\draw[plus,line width=1.3pt,->,shorten >=2pt] (w) to[bend left=\b] (u); \draw[plus,line width=1.3pt,->,shorten >=2pt] (w) to[bend left=\b] (v);}
\foreach \s in {.55,.85,1.15}{
 \draw[neg] (u) .. controls ({-3-1.5*\s},{1.05*\s}) and ({-3-1.5*\s},{-1.05*\s}) .. (u);
 \draw[neg] (v) .. controls ({3+1.5*\s},{1.05*\s}) and ({3+1.5*\s},{-1.05*\s}) .. (v);}
\node[vx,label={[lab]above:$u$}] at (u) {};
\node[vx,label={[lab]above:$w$}] at (w) {};
\node[vx,label={[lab]above:$v$}] at (v) {};
\node[slab] at (-1.5,.72) {$p$ positive edges};
\node[slab] at (1.5,.72) {$p$ positive edges};
\node[slab] at (-4.2,-1.05) {$p$ negative loops};
\node[slab] at (4.2,-1.05) {$p$ negative loops};
\end{tikzpicture}
\caption{The signed graph of Example~\ref{liftchange}, drawn for $p=3$. Thick links are positive and thin loops are negative.}
\label{fig:bundles}
\end{figure}

\subsection{The middle magnitude and two-edge cuts}

Suppose $G$ has $p$ disjoint frame bases for odd $p\ge3$.
Use Theorem~\ref{residual} with $s=p\one$ and $\beta=0$. Denote the
family of zero cycles of $x$ by $\mathcal Z$. Put
\[
 y=p\one+x,\qquad h=Ay/(2p)\in\Lambda.
\]
Indeed $Ax-pA\one\in2p\Lambda$. A binary solution of $Az=h$ gives
an integer flow $y-2pz$ with magnitudes in $\{p-1,p,p+1\}$. The
middle magnitude occurs exactly on the cycles of $\mathcal Z$.
We call such a solution a lift of $y$.

\begin{thm}[Localization at two-edge cuts]\label{local}
Let $G$ have $p$ disjoint frame bases, with $p\ge3$ odd, and define $y$
as above. Suppose every doubly unbalanced cut has size at least two.
If $y$ has no lift, at least
$2p$ pairwise anticomplete shores $R$ induce connected unbalanced graphs and satisfy
\begin{enumerate}
\item $d(R)=2$,
\item no edge of $\delta(R)$ lies on a zero cycle,
\item $R$ contains an odd number of entire cycles of $\mathcal Z$.
\end{enumerate}
In particular, the three-magnitude flow exists if fewer than $2p$ pairwise anticomplete
shores of cut size two can each induce a connected unbalanced graph.
\end{thm}
\begin{proof}
Use Lemma~\ref{bidirected} in $[0,1]$ with the real solution $y/(2p)$. There are at
least two counted components in \eqref{factor}, so their cuts are doubly unbalanced.
For each component $R$ define $W_R$ by summing $y_e$ on its cut when the maximizing
endpoint is zero and $2p-y_e$ when it is one. Each of these cut edges has $|d_e|=1$.
Their contributions to $2pD(\eta)$ and the upper bound in \eqref{factor} give
\[
                 \sum_R(2p-W_R)\ge4p.
\]
Every summand of $W_R$ is at least $p-1$. A cut of size three or more therefore gives
no positive deficit. On a two-edge cut, the number of crossing zero edges is even. With
two zeros the cost is $2p$. With none the cost is $2p-2,2p$ or $2p+2$. Thus every
positive deficit is two and both endpoints used in its calculation are the nearer
binary ones, namely $(1+x_e)/2$.

Fix a component giving positive deficit. Let $Z$ be the set of zero edges and extend
the cut choices to the binary vector $z^0=(\one+x-\one_Z)/2$. Internal integer
contributions have even total. The parity test for $R$ therefore uses
\[
 (h-Az^0)(R)=-\frac{p-1}{2}\cdot\frac{(Ax)(R)}p
                          +\frac{(A\one_Z)(R)}2 .
\]
The first term is even. In fact $Ax$ is divisible by $p$ and its sum on $R$ is even
because the two crossing entries are signs. The second term has the parity of the
number of zero cycles in $R$, since each has an odd number of negative edges and none
crosses the cut. The component is counted, so this number is odd. At least $2p$
positive deficits are required.
\end{proof}

If there are no two anticomplete negative cycles, then $\mathcal Z$
is empty by its even cardinality. Lemma~\ref{bidirected} rules out a
rounding obstruction even in the presence of bridges. Halving the
resulting flow gives magnitudes $(p-1)/2$ and $(p+1)/2$.

The total number of anticomplete negative cycles can be large
when few occur behind two-edge cuts. For example, take a path of
$m\ge2$ vertices with $p$ negative loops at each vertex. Give one
link multiplicity two and every other link multiplicity three.
The loops alone give $p$ disjoint frame bases. Alternate vertices
give $\lceil m/2\rceil$ pairwise anticomplete negative loops, while
only the doubled link bundle gives a two-edge cut.

\topic{The bridge case}
For a pairwise anticomplete family of connected unbalanced shores with unbalanced
complements, let $b$ count its one-edge shores and $c$ its two-edge shores. If every
such family satisfies
\[
                         (p+1)b+2c<4p ,
\]
then the same lift works. Indeed a bridge costs at least $p-1$ and the previous proof
still bounds the deficits on all larger cuts. For example, at $p=3$, allowing at most
one shore bounded by a bridge and at most three two-edge shores in each such family
gives $4+2\cdot3<12$.

\section{Cut parity and nearly balanced flows}\label{sec:parity}

We return to ordinary graphs. For $T=O(H)$ the size of a cut and
the discrepancy of a signing of $T$ have the same parity. We first
exploit this observation for a prescribed circular parameter, then
study the first case in which a single cut can violate the required
inequality.

\subsection{Rounding the cut bound}\label{sec:refine}

Let $T=O(H)$, $t=|T|>0$, and suppose that every odd cut has size at
least $\ell\ge3$. Choose the signing $\varepsilon$ of
Theorem~\ref{disc} for unit capacities. By \eqref{handshake}, the
discrepancy $j=|\varepsilon(S)|$ satisfies
\begin{equation}\label{dj}
 d(S)\ge\frac{\ell tj}{2(t-1)},\qquad d(S)\equiv j\pmod2,\qquad
 d(S)\ge\ell\ \text{ if $j$ is odd}.
\end{equation}
For $1\le j\le t/2$ let $d_j$ be the smallest integer allowed by
\eqref{dj}. These are all the nonzero discrepancies to consider, since
$\varepsilon$ is balanced.

\begin{prop}[Rounding by parity]\label{refined}
Under these hypotheses,
\[
 \phi_c(H)\le\frac2{1-\mu},\qquad
 \mu=\max_{1\le j\le t/2}\frac j{d_j}.
\]
\end{prop}
\begin{proof}
For every shore, $|\varepsilon(S)|\le\mu d(S)$ by the choice of
$d_j$. Lemma~\ref{feasible} gives $h$ with $\bd h=\varepsilon/2$
and $|h_e|\le\mu/2$. Since $\mu\le2(t-1)/(\ell t)<1$, we can use
Lemma~\ref{toflow}.
\end{proof}

For $\ell=9$, the bound $\phi_c\le5/2$ in Corollary~\ref{oddcuts}
holds for $t\le10$. The parity refinement extends it to $t\le16$,
as the next argument shows more generally.

\subsection{The parity bound}

\Needspace{9\baselineskip}
\begin{prop}[Parity bound]\label{paritybound}
Let $p\ge2$ and $c\ge1$ be integers. Suppose $T\subseteq V(H)$ has
even size $t>0$, every $T$-cut has at least $c$ edges and
\begin{equation}\label{parhyp}
 d(S)\equiv p\,|S\cap T|\pmod2\qquad(S\subseteq V(H)).
\end{equation}
Then $\D_p(H,T)$ contains a balanced signing if
\begin{equation}\label{range}
 (2p-c)t<2p+8-\frac8t.
\end{equation}
\end{prop}
\begin{proof}
For the signing of Theorem~\ref{disc}, put $\Delta=|\varepsilon(S)|$.
The discrepancy bound gives
\begin{equation}\label{gap}
 p\Delta-d(S)\le\Bigl(p-\frac{ct}{2(t-1)}\Bigr)\Delta.
\end{equation}
By \eqref{parhyp} the left side is even. If positive, the coefficient
on the right is positive too, so $\Delta\le t/2$ gives
\[
 2\le p\Delta-d(S)\le\frac{t\bigl((2p-c)t-2p\bigr)}{4(t-1)},
\]
contrary to \eqref{range}.
\end{proof}

\Needspace{8\baselineskip}
\begin{thm}[Odd cuts and nearly balanced flows]\label{ordinary}
Let $p\ge2$ be an integer. Suppose every odd cut of $H$ has size at
least $2p-1$. Write $T=O(H)$ and $t=|T|$. If
\[
 t\le2p+6\ \text{ for odd $p$},\qquad t\le2p+4\ \text{ for even $p$},
\]
then $\D_p(H,T)$ contains a balanced signing $\varepsilon$. For $t>0$
there are $p$ disjoint oriented $T$-joins of common boundary
$\varepsilon$ and a circular $2p/(p-1)$-flow of imbalance
$\varepsilon$. For $t=0$ there is a circular $2$-flow.
\end{thm}
\begin{proof}
For $t=0$ take $\varepsilon=0$ and orient each component Eulerianly.
Otherwise let $c=2p-1$. For odd $p$, \eqref{handshake} gives
\eqref{parhyp}. The condition $t+8/t<2p+8$ holds at both endpoints
of $[2,2p+6]$ and hence throughout by convexity.

For even $p$, the coefficient in \eqref{gap} is
$(t-2p)/(2(t-1))$. It is nonpositive for $t\le2p$ and at most
$2/(2p+3)$ for $t\le2p+4$. If $\Delta$ is even, then
$p\Delta-d(S)$ is even and at most $2(p+2)/(2p+3)<2$. If $\Delta$
is odd, then $\Delta\le p+1$ since $p+2$ is even, giving
$p\Delta-d(S)\le2(p+1)/(2p+3)<1$. In either case $p\Delta\le d(S)$.
Apply Proposition~\ref{joins} and Lemma~\ref{modorient} in both cases.
\end{proof}

\begin{rem}\label{nonplanar}
Han, Li, Wu and Zhang \cite[Theorem~1.4]{HLWZ} constructed, for every
$k\ge5$, a $(4k+1)$-edge-connected graph admitting no orientation
whose imbalances are divisible by $2k+1$. By Lemma~\ref{modorient}
this excludes a circular $(2+1/k)$-flow. Thus for odd $p=2k+1\ge11$
we cannot drop the restriction on $t$ in Theorem~\ref{ordinary}.
\end{rem}

\subsection{The first case beyond the parity bound}

Write $e(Z)$ for the number of edges with both ends in $Z$.

\begin{lem}\label{first}
Assume the cut and parity hypotheses of Proposition~\ref{paritybound}.
Let $(c,t)=(2p-1,2p+8)$ for odd $p\ge3$ or $(2p-2,p+4)$ for even $p\ge4$.
If $\D_p(H,T)$ contains no signing, then splitting pairs of links and
discarding loops and isolated nonterminals gives a connected loopless
$c$-regular graph $H'$ on $T$ with the same cut hypotheses and still
no signing in $\D_p(H',T)$. There is a bisection $X,Y$ of $T$ whose
signing satisfies every cut inequality except on $X,Y$, where
$d(X)=pn-2$ for $n=t/2$. With $k=(c-p)/2$ the two shores satisfy
\begin{equation}\label{sparse}
 e(X)=e(Y)=kn+1,\qquad e(Z)\le k|Z|
 \quad\text{for every proper subset $Z$ of either shore}.
\end{equation}
\end{lem}
\begin{proof}
Use $\beta=\one_T/2$ in Lemma~\ref{split}. The active cuts are the
$T$-cuts, all of parity $p\equiv c\pmod2$. Nonterminals have even
degree and terminals have degree congruent to $c$. Hence we can split
until only terminals of degree $c$ remain. Each split preserves cut
parities and lifts any solution of \eqref{Dg} by using the new link's
value along the two-edge path. Thus no signing becomes feasible.

If the reduced graph is disconnected, each component has an even
number $t'$ of terminals, since no $T$-cut is empty. Hence
$2\le t'\le t-2$. For odd $p$, \eqref{range} holds as in
Theorem~\ref{ordinary}. For even $p$ it reads $2t'+8/t'<2p+8$,
true by convexity on $[2,p+2]$. The component signings given by
Proposition~\ref{paritybound} would combine to a feasible signing.

Take $X,Y$ to be the sign classes given by Theorem~\ref{disc} on
$H'$. In both cases the coefficient in \eqref{gap} is $4/(t-1)$.
For $\Delta\le n-1$ the gap is less than two and even, so is
nonpositive. For $\Delta=n$ the shore is $X$ or $Y$ and the gap is
at most $4n/(2n-1)<4$. It must therefore equal two. Finally use
$2e(Z)=c|Z|-d(Z)$ and $\Delta=|Z|$ on subsets of each shore to obtain
\eqref{sparse}.
\end{proof}

For odd $p$ one can decide exactly which exchanges repair the
exceptional cut. In the following statement $X$ is the positive
class and $Y$ the negative class. We work in the reduced loopless
graph of Lemma~\ref{first}.

\begin{prop}[An exact exchange test]\label{exchange}
Let $p\ge3$ be odd and $H$ be $(2p-1)$-regular on $2n$ vertices. Suppose the signs on
$X,Y$ violate only the bisection inequality, with $d(X)=pn-2$. Set $k=(p-1)/2$. For
$A\subseteq X$, $B\subseteq Y$ put
\[
 r_X(A)= e(X)-e(X\sm A)-k|A|,\qquad
 r_Y(B)= e(Y)-e(Y\sm B)-k|B|.
\]
Here $e(Z)$ counts internal links and $e(A,B)$ counts links between the two sets.
Exchanging $x\in X$ and $y\in Y$ works exactly when
\[
 \min_{x\in A\subseteq X,\ y\in B\subseteq Y}
 \bigl(r_X(A)+r_Y(B)+e(A,B)\bigr)\ \ge\ p+1 .
\]
\end{prop}
\begin{proof}
Test directed discrepancies $p\varepsilon(S)-d(S)$, using also the complement. Only
sets containing $y$ and omitting $x$ can get worse, and the old positive violation on
$X$ decreases by $2p$. Write $S=(X\sm A)\cup B$ for a set getting worse. Its new signed
sum is $n+2-|A|-|B|$. Its cut is
\[
 pn-2-(2p-1)(|A|+|B|)+2\bigl(e(X)-e(X\sm A)+e(Y)-e(Y\sm B)+e(A,B)\bigr).
\]
Subtracting the cut size from $p$ times the new sum gives
$2(p+1-r_X(A)-r_Y(B)-e(A,B))$. This proves both directions.
\end{proof}

For $p=5$ both $r_X$ and $r_Y$ are at least one on nonempty sets by \eqref{sparse}. If
$x$ and $y$ are joined by three links, an exchange fails precisely when some $A\ni x$
and $B\ni y$ satisfy $r_X(A)=r_Y(B)=1$ and exactly three links between $A,B$.
Equivalently, both remaining induced subgraphs have twice as many edges as vertices,
and no further link joins the removed sets.

The test reduces to a minimum cut. Minimize $d(S)-p\varepsilon'(S)$ subject to $y\in
S$, $x\notin S$, where $\varepsilon'$ is the exchanged signing. Place source arcs of
capacity $p$ at positive vertices and sink arcs of capacity $p$ at negative ones.
Identify $y$ with the source and $x$ with the sink. With unit capacity in both
directions on every original link, the cut capacity is $pn+d(S)-p\varepsilon^{\prime}(S)$.

At $p=3$, each shore spans eight edges on seven vertices, while every
proper subset spans at most as many edges as vertices. The exchange
argument in Appendix~\ref{app} excludes this case.

\begin{thm}[Fourteen odd vertices]\label{fourteenflow}
If $H$ has at most fourteen odd-degree vertices and every odd cut
has at least five edges, then $\D_3(H,O(H))$ contains a balanced
signing. In particular $H$ has a circular $3$-flow with all
imbalances in $\{0,\pm1\}$.
\end{thm}
Indeed, once the signing exists, Lemma~\ref{modorient} supplies the flow.
Its magnitudes can be made integral by applying Lemma~\ref{round}
in the flow orientation with bounds one and two.

\subsection{Joining solutions across a cut}

When the terminals are the odd-degree vertices, a small even cut
can allow us to apply the bounds separately on the two sides.

\Needspace{9\baselineskip}
\begin{thm}[Gluing terminal signs]\label{glue}
Let $p\ge3$ be odd, put $c=2p-1$ and suppose every odd cut of $H$ has size at least $c$.
Put $b=2p+6$ for $p\ge5$ and $b=14$ for $p=3$. Suppose an even cut separates two shores
each containing at most $b$ odd vertices.
\begin{enumerate}
\item If the cut has size two, $\D_p(H,O(H))$ contains a balanced signing.
\item If the cut has size four, the same holds provided neither shore contains a subset
$U$ with $d_H(U)=c$ incident with exactly two of the four cut links.
\end{enumerate}

\end{thm}
\begin{proof}
On each side remove the cut links and replace each pair of loose ends by a link,
keeping loops if the ends coincide. The odd vertices of the side are unchanged. For a
set meeting $a$ ends, its cut decreases by twice the number of pairs wholly in the set.
Since the separating cut is even, each side contains an even number
of odd vertices. Thus if more than half the ends lie in the set we may
test its complement within that side, which has the same completed cut
and the same terminal parity. With two ends this proves the required lower bound. With
four ends we need only consider $a=2$ after complementation. A decrease by two on an
odd cut then does no harm by the hypothesis and parity.

By Theorems~\ref{ordinary} and~\ref{fourteenflow} and Lemma~\ref{modorient}, orient
each completed side with imbalance $p$ times a signing. Each virtual link gives
opposite directions at its two ends. Reversing the whole orientation is allowed. At
size two this suffices. At size four, index the ends by the four cut links. Up to
complementation there are three choices of a pair of outgoing ends. Each of the three
pairings permits two of these choices and excludes a different one. Every pairing has a
solution, and each outgoing pair is forbidden by one pairing. Thus at least two choices
occur on each side. There is a common choice. Reverse one orientation if necessary,
restore the cut links and discard the virtual links. All vertex imbalances are preserved.
The two-link argument also works recursively whenever the final pieces
admit the required orientations.
\end{proof}

\Needspace{14\baselineskip}
\section{Further questions on orientations and flows}\label{sec:questions}

\topic{Eighteen odd vertices}
For $p=5$, Theorem~\ref{ordinary} gives a circular $5/2$-flow
with a nearly balanced orientation whenever all odd cuts have size
at least nine and there are at most sixteen odd vertices. What can
happen at eighteen? The following reduction also preserves planarity.

\begin{prop}[Eighteen odd vertices]\label{reduce}
Suppose that $H_0$ has eighteen odd vertices, every odd cut has size
at least nine, and $\D_5(H_0,O(H_0))$ contains no signing.
Then there is a connected loopless $9$-regular multigraph $H$ on
eighteen vertices with no orientation of imbalance divisible by
five at every vertex. If $H_0$ is plane, $H$ can be taken plane.
Its minimum cut is at least eight,
every edge multiplicity is at most three, and
\[
 e(S)\le 5(|S|-1)-3\qquad (3\le |S|\le17).
\]
It has a bisection with $19$ internal edges on each side and $43$
crossing edges, whose signing satisfies every other cut inequality.
\end{prop}
\begin{proof}
Apply Lemma~\ref{first} to $H_0$ with $p=5$ and $c=9$, using
consecutive pairs as permitted by Lemma~\ref{split} if an embedding
is given. At degree nine the only possible imbalances
divisible by five are $\pm5$, so Lemma~\ref{modorient} excludes such
an orientation. The bisection follows from \eqref{sparse}.

If a connected subgraph on at least two vertices realizes all zero-sum
targets modulo five by signs, contract it. At most sixteen odd vertices
remain, and odd cuts lift unchanged. Theorem~\ref{ordinary} and
Lemma~\ref{modorient} orient the contraction with all imbalances divisible
by five. Solving the residual demand on the subgraph gives the forbidden
orientation. This excludes four parallel links. If the displayed
estimate failed, a smallest violating set $S$ would
induce at least $5(|S|-1)-2$ edges. Since pairs have multiplicity at
most three, the strict density argument in the proof of
Theorem~\ref{trees}(b) applies to this set and realizes every target.
Finally, on a smaller shore of size $3\le s\le8$
the estimate gives $d(S)\ge16-s$. For $s=9$ use the odd-cut bound
and for $s=1,2$ use regularity and the multiplicity bound.
\end{proof}

Must some pair across the bisection pass the test in
Proposition~\ref{exchange}? An affirmative answer in the plane would
also settle the eighteen-face case of the map to $C_5$ in \cite{Color}.

\topic{Few odd vertices}
For odd $p\ge3$, let $t(p)$ be the supremum of the even integers
$t$ for which every graph with at most $t$ odd vertices and all odd
cuts of size at least $2p-1$ has a circular $2p/(p-1)$-flow.
Theorems~\ref{ordinary} and~\ref{fourteenflow} give $t(p)\ge2p+6$
and $t(3)\ge14$. Remark~\ref{nonplanar} gives finiteness for
$p\ge11$. How fast does $t(p)$ grow?
For $p=3$ with sixteen odd vertices, \eqref{gap} allows a gap of two
at discrepancies six, seven and eight. An extension of the exchange
argument would have to account for more than one possible bad cut.

\topic{Prescribing parity}
At $\lambda\ge2p$, is \eqref{scond} sufficient for every prescribed
lattice class without any further restriction on the eligible shores?

\topic{Zero cycles}
Under the hypotheses of Theorem~\ref{residual}, can we choose the
integral boundary $h$ in the fixed class $As+2p\Lambda$ so that
no zero cycles remain? For odd $p>3$ this is exactly the signed
modular Nash--Williams question. Example~\ref{liftchange} shows
why one must allow $h$ to vary.
If no three negative cycles are pairwise anticomplete,
\cite[Theorem~8.1, $j=0$]{SM} gives an affirmative answer. Indeed a solution by signs is itself an odd lift,
so it lies in the required class by the proof of Theorem~\ref{residual}.

\appendix

\Needspace{11\baselineskip}
\section{Fourteen vertices of odd degree}\label{app}

We prove Theorem~\ref{fourteenflow}. Theorem~\ref{ordinary} covers
at most twelve odd vertices. If the assertion fails for fourteen,
Lemma~\ref{first} with $p=3$ and $c=5$ gives a connected loopless
quintic graph $H$ on fourteen vertices. Every odd cut has size at
least five, $\D_3(H,V(H))$ contains no signing, and $H$ has a
bisection $X,Y$ such that
\begin{equation}\label{eight}
 e(X)=e(Y)=8,\qquad e(Z)\le|Z|\quad
 \text{for every proper subset $Z$ of either shore}.
\end{equation}
We use \eqref{eight} to find an exchange of one vertex of each shore
which certifies an orientation with imbalances $\pm3$.

\subsection{An orientation certificate}

At degree five the only imbalances divisible by three are $\pm3$.
By Lemma~\ref{modorient}, $H$ therefore has no orientation with all
imbalances divisible by three.

\begin{lem}\label{simple}
The graph $H$ is simple.
\end{lem}
\begin{proof}
Suppose $u,v$ are joined by $m\ge2$ links. Identify them and remove
the resulting loops. The new vertex has even degree $10-2m$, leaving
twelve odd vertices. Odd cuts lift unchanged. Theorem~\ref{ordinary}
and Lemma~\ref{modorient} therefore give an orientation with all
imbalances divisible by three. Restoring $u,v$, their imbalances
from the already oriented edges sum to zero modulo three. The bundle
can contribute $m-2j$ at $u$ for $j=0,1,2$, covering all three
residues. Choose $j$ to cancel the residue at $u$ and hence at $v$,
a contradiction.
\end{proof}

\Needspace{6\baselineskip}
Call a partition $X',Y'$ \emph{good} if each component on either
shore is a tree or is unicyclic, and crossing edges match the tree
components on the two shores bijectively. More precisely, a set $M$
of crossing edges has one end in each tree and no ends in the
unicyclic components. We use the sufficient direction of the
criterion of da Silva and Dahab \cite{DD}.

\begin{lem}\label{certificate}
There is no good partition of $V(H)$.
\end{lem}
\begin{proof}
For such a partition direct $M$ from $Y'$ to $X'$ and all other
crossing edges from $X'$ to $Y'$. In $X'$ orient each tree away from
its matched vertex. In each unicyclic component orient the cycle
cyclically and all other edges away from it. Reverse these instructions
in $Y'$ (Figure~\ref{fig:certificate}). Each vertex in $X'$ has
indegree one and each vertex in $Y'$ has outdegree one, contradicting
the absence of such an orientation.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=.90]
\fill[pale,rounded corners=6pt] (-5.1,.75) rectangle (5.1,2.75);
\fill[pale!55,rounded corners=6pt] (-5.1,-2.75) rectangle (5.1,-.75);
\node[lab] at (-4.65,2.35) {$X'$}; \node[lab] at (-4.65,-2.35) {$Y'$};
\coordinate (r) at (-2.2,1.15); \coordinate (a) at (-3.2,2.10); \coordinate (b) at (-1.3,2.10);
\begin{scope}[neg,->,shorten >=2.2pt,shorten <=1pt]
\draw (r)--(a); \draw (r)--(b);
\end{scope}
\coordinate (e) at (2.0,1.2); \coordinate (f) at (3.0,1.2); \coordinate (g) at (2.5,2.0); \coordinate (h) at (3.9,1.7);
\begin{scope}[neg,->,shorten >=2.2pt,shorten <=1pt]
\draw (e)--(f); \draw (f)--(g); \draw (g)--(e); \draw (f)--(h);
\end{scope}
\coordinate (R) at (-2.2,-1.15); \coordinate (A) at (-3.1,-2.1); \coordinate (B) at (-1.2,-2.1);
\begin{scope}[neg,->,shorten >=2.2pt,shorten <=1pt]
\draw (A)--(R); \draw (B)--(R);
\end{scope}
\coordinate (E) at (2.0,-1.2); \coordinate (F) at (3.0,-1.2); \coordinate (G) at (2.5,-2.0); \coordinate (I) at (3.7,-2.3);
\begin{scope}[neg,->,shorten >=2.2pt,shorten <=1pt]
\draw (E)--(F); \draw (F)--(G); \draw (G)--(E); \draw (I)--(G);
\end{scope}
\draw[sea,line width=1.9pt,-{Stealth[length=7pt,width=6pt]},shorten >=3pt,shorten <=3pt] (R)--(r);
\node[lab,sea,anchor=east] at (-2.3,0) {edge of $M$};
\begin{scope}[ink!65,line width=.6pt,->,shorten >=2.2pt,shorten <=1pt,densely dashed]
\draw (b) to[bend left=8] (B); \draw (e)--(B); \draw (e)--(E); \draw (f)--(F); \draw (h) to[bend left=10] (I);
\end{scope}
\node[lab,anchor=west] at (4.1,0) {other edges};
\foreach \v in {r,a,b,e,f,g,h,R,A,B,E,F,G,I}{\node[vx] at (\v) {};}
\end{tikzpicture}
\caption{A schematic orientation for Lemma~\ref{certificate}.
Each tree uses one edge of $M$. Dashed edges run from $X'$ to $Y'$.
Only a selection of the latter edges is drawn.}
\label{fig:certificate}
\end{figure}

\subsection{Three shapes and one exchange}

The following discussion is symmetric in $X,Y$. Consider the original shore $X$. Its
induced subgraph is connected,
since otherwise summing \eqref{eight} over components gives $e(X)\le7$.
Deleting any vertex leaves at most six edges, so the internal degrees
are at least two. Their sum is $16$. Thus one vertex has degree four
or two vertices have degree three, and all others have degree two.
Following the paths of degree-two vertices gives the three shapes in
Figure~\ref{fig:shapes}. The same holds for $Y$.

\begin{itemize}
\item A \emph{figure eight} has two cycles meeting at a single hub.
\item A \emph{theta} has three internally disjoint paths between two
branch vertices.
\item A \emph{barbell} has two disjoint cycles joined by a path whose
ends are the branch vertices. Its only possible internal vertex is
called the \emph{stem}. There is room for at most one since the
cycles each have at least three vertices.
\end{itemize}
A hub has one neighbor across the cut, a branch vertex has two, and
every other vertex has three.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1]
\begin{scope}[shift={(-5,0)}]
\coordinate (h) at (0,0);
\foreach \n/\x/\y in {a/-.8/.65,b/-1.6/0,c/-.8/-.65,d/.8/.65,e/1.6/0,f/.8/-.65}{\coordinate (\n) at (\x,\y);}
\draw[neg] (h)--(a)--(b)--(c)--(h)--(d)--(e)--(f)--cycle;
\foreach \v in {a,b,c,d,e,f}{\node[vx] at (\v) {};}
\node[circle,inner sep=2.2pt,fill=sea] at (h) {};
\node[slab,sea] at (0,.33) {1};
\foreach \v/\p in {a/above,b/left,c/below,d/above,e/right,f/below}{\node[slab,\p] at (\v) {3};}
\node[lab] at (0,-1.55) {figure eight};
\end{scope}
\begin{scope}[shift={(0,0)}]
\foreach \n/\x/\y in {l/-1.35/0,r/1.35/0,a/-.5/.8,b/.5/.8,c/0/0,d/-.5/-.8,e/.5/-.8}{\coordinate (\n) at (\x,\y);}
\draw[neg] (l)--(a)--(b)--(r)--(c)--(l)--(d)--(e)--(r);
\foreach \v in {a,b,c,d,e}{\node[vx] at (\v) {};}
\foreach \v in {l,r}{\node[circle,inner sep=2.2pt,fill=sea] at (\v) {};}
\node[slab,sea,left] at (l) {2}; \node[slab,sea,right] at (r) {2};
\foreach \v/\p in {a/above,b/above,c/above,d/below,e/below}{\node[slab,\p] at (\v) {3};}
\node[lab] at (0,-1.55) {theta};
\end{scope}
\begin{scope}[shift={(5,0)}]
\foreach \n/\x/\y in {a/-1.75/.6,b/-1.75/-.6,l/-.85/0,s/0/0,r/.85/0,c/1.75/.6,d/1.75/-.6}{\coordinate (\n) at (\x,\y);}
\draw[neg] (l)--(a)--(b)--(l)--(s)--(r)--(c)--(d)--(r);
\foreach \v in {a,b,c,d,s}{\node[vx] at (\v) {};}
\foreach \v in {l,r}{\node[circle,inner sep=2.2pt,fill=sea] at (\v) {};}
\node[slab,sea,above] at (l) {2}; \node[slab,sea,above] at (r) {2};
\foreach \v/\p in {a/above,b/below,c/above,d/below,s/above}{\node[slab,\p] at (\v) {3};}
\node[slab] at (0,-.35) {stem};
\node[lab] at (0,-1.55) {barbell};
\end{scope}
\end{tikzpicture}
\caption{One instance of each possible shape. Numbers indicate crossing degrees.}
\label{fig:shapes}
\end{figure}

To exchange $x\in X$ and $y\in Y$ put
$X'=(X\sm\{x\})\cup\{y\}$ and $Y'=(Y\sm\{y\})\cup\{x\}$.
We count trees after deletion and then after insertion.

\Needspace{6\baselineskip}
\begin{lem}\label{count2}
\begin{enumerate}
\item Deleting a vertex of internal degree $i$ from either shore leaves
$i-2$ tree components. All other components are unicyclic.
\item Suppose every component of a graph is a tree or is unicyclic.
Add a vertex with $s$ links to distinct vertices, meeting $k$ tree components.
Its new component is a tree if $s=k$ and unicyclic if $s=k+1$.
\end{enumerate}
\end{lem}
\begin{proof}
By \eqref{eight} each remaining component has at most as many edges
as vertices. The excess of vertices over edges is one on a tree and
zero on a unicyclic component. In (a) the total excess is
$6-(8-i)=i-2$. In (b) the new component has excess $1+k-s$.
\end{proof}

\topic{A figure eight}
Let $x$ be the hub in $X$ and exchange it with its only crossing
neighbor $y$. Removing $x$ leaves two paths $P_1,P_2$, each with a
neighbor of $x$. In $Y'$ the vertex $x$ is isolated. Write $i$ for
the internal degree of $y$, so $y$ has $4-i$ neighbors among the paths.

If $i=2$, the two new edges at $y$ either join the paths into one
tree or make one path unicyclic, leaving the other a tree. Match
the sole tree in $X'$ to $x$, the sole tree in $Y'$.

If $i=3$, say $y$ attaches to $P_1$. Match $P_2$ to $x$ and the
tree on $P_1\cup\{y\}$ to the unique tree in $Y\sm\{y\}$, using
an edge from $y$ to the latter. Such an edge exists by connectivity
of $H[Y]$.

If $i=4$, both shores were figure eights. Removing $y$ leaves two
paths $Q_1,Q_2$. Of the $5\cdot7-2\cdot8=19$ original crossing edges,
all except $xy$ join a $P_i$ to a $Q_j$. Select one, match $x$ to
the remaining $P$-path and $y$ to the remaining $Q$-path. In each
case the partition is good, contradicting Lemma~\ref{certificate}.

\topic{A theta}
Suppose $H[X]$ is a theta. Removing a branch vertex $x$ leaves
a tree. If $H[Y]$ is also a theta, exchange $x$ with any branch
vertex $y$ of $Y$. Otherwise $H[Y]$ is a barbell. Since $x$ has
two crossing neighbors, at least one lies on a cycle of the barbell.
Choose $y$ to be that cycle's branch vertex and exchange $x,y$.

In either case $H[Y\sm\{y\}]$ has exactly one tree, the entire
remainder of a theta or the path left from the chosen cycle of a
barbell. If $xy$ is absent, $x$ has two neighbors in $Y\sm\{y\}$,
at least one in that tree. Also $y$ has two neighbors in the tree
$H[X\sm\{x\}]$. By Lemma~\ref{count2} all components on both new
shores are unicyclic. If $xy$ is present, each exchanged vertex
attaches by just one edge. Thus $H[X']$ is a tree and $H[Y']$ has
exactly one tree. Connectivity supplies a crossing edge from this
tree to $X'$. Both cases again give a good partition.

\subsection{Two barbells}

Both shores must now be barbells. Write $X_1,X_2$ for the vertex
sets of the cycles in $X$, with branches $x_1,x_2$. Put
$P_i=X_i\sm\{x_i\}$, the path left on removing $x_i$ and the only
tree component of $H[X\sm\{x_i\}]$. Define $Y_j,y_j,Q_j$ similarly.
We first identify three configurations that a single exchange excludes
(Figure~\ref{fig:rules}).

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1]
\newcommand{\twocycles}{
 \coordinate (x) at (-.95,.75); \coordinate (p) at (-1.75,-.45); \coordinate (pp) at (-.75,-.6);
 \coordinate (y) at (.95,.75); \coordinate (q) at (.75,-.6); \coordinate (qq) at (1.75,-.45);
 \draw[neg] (x)--(p)--(pp)--cycle (y)--(q)--(qq)--cycle;
 \draw[neg,densely dotted] (x)--(-1.6,1.25); \draw[neg,densely dotted] (y)--(1.6,1.25);
 \node[lab] at (-1.17,-.1) {$X_i$}; \node[lab] at (1.2,-.1) {$Y_j$};}
\newcommand{\rulevertices}{\foreach \v in {p,pp,q,qq}{\node[vx] at (\v) {};} \foreach \v in {x,y}{\node[circle,inner sep=2.2pt,fill=sea] at (\v) {};}
 \node[lab,above=1pt] at (x) {$x_i$}; \node[lab,above=1pt] at (y) {$y_j$};}
\begin{scope}[shift={(-5.1,0)}]
\twocycles
\draw[sea,line width=1.4pt] (x)--(y); \draw[sea,line width=1.4pt] (pp)--(q);
\rulevertices
\node[lab] at (0,-1.35) {Rule 1};
\end{scope}
\begin{scope}[shift={(0,0)}]
\twocycles
\draw[sea,line width=1.4pt] (x)--(q); \draw[sea,line width=1.4pt] (pp)--(q);
\rulevertices
\node[lab,below right=0pt] at (q) {$z$};
\node[lab] at (0,-1.35) {Rule 2};
\end{scope}
\begin{scope}[shift={(5.1,0)}]
\twocycles
\draw[sea,line width=1.4pt] (x)--(q); \draw[sea,line width=1.4pt] (pp)--(y);
\rulevertices
\node[lab] at (0,-1.35) {Rule 3};
\end{scope}
\end{tikzpicture}
\caption{Forbidden configurations from Lemma~\ref{rules}. The cycles
are shown as triangles. In (1) the second edge may also meet one
branch vertex. In (2) $z$ may be any nonbranch vertex, including a
stem. In (3) the two branch vertices are nonadjacent.}
\label{fig:rules}
\end{figure}

\Needspace{8\baselineskip}
\begin{lem}\label{rules}
None of the following can occur, with either choice of the two shores.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item $x_iy_j$ is an edge and there is another edge between $X_i$ and $Y_j$.
\item A nonbranch vertex $z\in Y$ is adjacent to $x_i$ and to some
vertex of $P_i$.
\item $x_i$ and $y_j$ are nonadjacent, $x_i$ has a neighbor in $Q_j$
and $y_j$ has a neighbor in $P_i$.
\end{enumerate}
\end{lem}
\begin{proof}
Each configuration gives a good partition.

(1) Exchange $x_i,y_j$. Each attaches by one edge. On $X'$ the
unique tree consists of $P_i$ together with $y_j$ if it attaches
there, and just $P_i$ otherwise. Similarly the other tree contains
$Q_j$. An edge between $P_i$ and $Q_j$ matches the trees directly.
If the second edge instead joins $x_i$ to $Q_j$, then $x_i$ belongs
to the tree containing $Q_j$, so use an original cycle edge from
$x_i$ to $P_i$. An edge from $y_j$ to $P_i$ works symmetrically.

(2) Exchange $x_i,z$. Removing $z$ leaves only unicyclic components,
and $x_i$ attaches by one edge. The two remaining crossing neighbors
of $z$ include a vertex of $P_i$. Thus $z$ joins two edges to a
graph with one tree, meeting that tree. By Lemma~\ref{count2} all
components on both new shores are unicyclic.

(3) Exchange $x_i,y_j$. Each attaches by two edges, meeting the
unique tree left on the receiving shore. Again all components are
unicyclic.
\end{proof}

\topic{The final count}
For $j=1,2$, let $U_j$ consist of all nonbranch vertices of $Y$
outside $Y_j$. There are five nonbranch vertices in $Y$, of which
$|Q_j|\ge2$ lie on $Y_j$. Hence $|U_j|\le3$, whether or not a stem
exists. By Lemma~\ref{rules}(2), $x_i$ and any $a\in P_i$ have
disjoint neighborhoods in $U_j$.

Suppose first that $x_iy_j$ is an edge. By Lemma~\ref{rules}(1), a vertex $a\in P_i$
has no neighbor in $Y_j$. It cannot meet the other branch $y_{3-j}$
either. Indeed, by (2) with the shores reversed, this would preclude
any other neighbor on $Y_{3-j}$, leaving at most the stem as a
second neighbor. Thus all three crossing neighbors of $a$ lie in
$U_j$ and exhaust it. The second crossing neighbor of $x_i$ cannot
lie in $Y_j$ by (1), or in $U_j$ by (2). It must be $y_{3-j}$, but
then (1) also forbids any neighbor of $a$ on $Y_{3-j}$. This leaves
at most the stem, a contradiction.

Thus no crossing edge joins two branches. Choose $y_j$.
At least one of its two crossing neighbors, say $a\in P_i$, lies on
a cycle. If $a$ met both branches of $Y$, rule (3) would prevent
$x_i$ from meeting either $Q_1$ or $Q_2$. Both crossing neighbors
of $x_i$ would have to be off the two cycles. There is at most one
such vertex, and $H$ is simple. Hence $a$ misses the other branch.

Rule (2) with the shores reversed now excludes $Q_j$ for the other
two neighbors of $a$ across the cut. They both lie in $U_j$.
By (3) both crossing neighbors of $x_i$ also lie in $U_j$. By (2)
these pairs are disjoint, forcing $|U_j|\ge4$. This contradiction
proves Theorem~\ref{fourteenflow}.\qed

\room{8\baselineskip}
\section*{Acknowledgments}
The terminal estimates in Section~\ref{sec:terminal}, their parity
refinements in Section~\ref{sec:parity} and the exchange argument in
Appendix~\ref{app} grew out of joint work with Reza Naserasr
\cite{JN}. I thank him for permission to publish this material here
and for his preprint \cite{N}, whose splitting and contraction
argument is the starting point for the terminal estimates.

\section*{AI disclosure}
The author used Astra 6.3 to assist in preparing the manuscript. The author has
verified all results, proofs and references and takes full responsibility for the
content of the paper.

\Needspace{8\baselineskip}

\end{document}